\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,mathtools,amssymb,amsthm,booktabs,microtype}
\usepackage[letterpaper,margin=1.1in,headheight=15pt]{geometry}
\usepackage{fancyhdr,xcolor}
\definecolor{ink}{RGB}{24,64,99}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink]{hyperref}
\newcommand{\paperauthor}{Yusuke Watanabe}
\hypersetup{
  pdftitle={Permanents and their coefficients in individual covers of dense bipartite graphs},
  pdfauthor={\paperauthor}
}
\allowdisplaybreaks[2]
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}[lemma]{Proposition}
\numberwithin{equation}{section}
\newcommand{\per}{\operatorname{per}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\E}{\mathbb E}
\newcommand{\Prb}{\mathbb P}
\newcommand{\R}{\mathbb R}
\newcommand{\one}{\mathbf 1}
\newcommand{\D}{\mathcal D}
\newcommand{\T}{\mathcal T}
\newcommand{\J}{\mathcal J}
\newcommand{\F}{\mathcal F}
\newcommand{\B}{\mathcal B}
\newcommand{\eps}{\varepsilon}
\newcommand{\LL}{\mathcal L}
\newcommand{\bip}[1]{\begin{pmatrix}0&#1\\#1^{\mathsf T}&0\end{pmatrix}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\textup{doi:#1}}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{\textup{arXiv:#1}}}
\title{\bfseries\color{ink}\LARGE Permanents and their coefficients in\\individual covers of dense bipartite graphs}
\author{\paperauthor}
\date{30 December 2026}
\begin{document}
\thispagestyle{plain}
\makeatletter
\begin{center}
{\@title\par}
\medskip
{\large\@author\par}
\smallskip
{\small\@date\par}
\end{center}
\makeatother

\begin{abstract}
A lift replaces each matrix entry by that entry times an arbitrary
permutation matrix of order $M$. We study two inequalities proposed
by Vontobel. For sufficiently large $n$, every lift of an $n$ by $n$
matrix with entries in $[1,n^{1/1000}]$ has permanent at most the
$M$th power of the original permanent, uniformly in $M$. For a matrix
of indeterminates we also prove the comparison at every monomial
whose exponents lie in $[M/(2n),2M/n]$ when $M\ge n^{17/4}$.
Our more general hypotheses allow zeros and, for $M\ge n^{29/4}$,
arbitrarily small positive counts subject to a density and mixing
condition on the normalized exponent table. Both results include
an equality criterion and a logarithmic deficit of optimal order.
We combine a matching entropy comparison with short alternating
cycles, a local probability estimate in growing dimension and
coefficient extraction for rare edges.
\end{abstract}

\section{Two comparisons for a single lift}\label{sec:main}

Let $A$ be a nonnegative $n$ by $n$ matrix. Assign a permutation
$\pi_{ij}$ of $[M]=\{1,\ldots,M\}$ to every position. The lift
$W=A^\pi$ has entries
\[
 W_{(i,a),(j,b)}= A_{ij}\one_{\{\pi_{ij}(a)=b\}} .
\]
In the bipartite support graph, each base vertex has $M$ copies.
We may relabel the copies independently at every vertex. A lift is
\emph{trivial} if some relabelling makes all permutations on positive
entries identities. A trivial lift consists of $M$ disjoint copies
of the base, so its permanent is $(\per A)^M$.

For doubly stochastic $A$ put
\[
 d_a=\sum_{ij} A_{ij}\one_{\{\pi_{ij}(a)\ne a\}},\qquad
 \J_A(\pi)=\min_{\text{relabellings}}\sum_{a=1}^M\log(1+d_a).
\]
The quantity $d_a$ uses the permutations after relabelling. We also
write $\J(W)=\J_A(\pi)$. All logarithms are natural. We use
$\sigma_2$ for the second largest singular value, with multiplicity.

\subsection{The value of the permanent}

\begin{theorem}\label{thm}
There exists an absolute $n_0$ such that for $n\ge n_0$, if $A$ is
doubly stochastic and
\begin{equation}\label{cond}
       \max_{ij} A_{ij}\le n^{-1+1/500},
       \qquad 1-\sigma_2(A)^2\ge n^{-1/1000},
\end{equation}
then for every $M\ge1$ and every lift $W$,
\begin{equation}\label{target}
      \frac{\per W}{(\per A)^M}\le \exp(-10^{-7}\J(W)).
\end{equation}
In particular $\per W=(\per A)^M$ holds exactly for trivial lifts.
\end{theorem}

\begin{corollary}\label{positive}
For $n\ge n_0$, suppose that positive row and column multiplications
put the entries of a matrix $X$ in $[1,n^{1/1000}]$. For every $M$
and every lift $X^\pi$,
$\per X^\pi\le(\per X)^M$, with equality exactly for trivial lifts.
The estimate \eqref{target} holds with $\J$ computed after doubly
stochastic scaling.
\end{corollary}

\begin{proof}
The ratio is invariant under scaling, so take $1\le X_{ij}\le K_0=n^{1/1000}$.
Maximize $\sum U_{ij}\log(X_{ij}/U_{ij})$ over doubly stochastic $U$.
Mixing with the uniform matrix shows the maximizer is positive.
Multipliers give $A_{ij}=s_i X_{ij}t_j$. Put $S=\sum s_i$, $T=\sum t_j$.
Then $s_iT,t_jS\in[1/K_0,1]$ and $ST\ge n/K_0$, so $\max A_{ij}\le K_0^2/n$.
For mean-zero unit vectors $f,g$,
\[
  2-2 f^\mathsf T A g
  \ge \sum_{ij}s_it_j(f_i-g_j)^2\ge 2/K_0.
\]
Indeed, centering at the two weighted means leaves two variance
terms and a nonnegative square. The first term is
$\min_c\sum_i s_iT(f_i-c)^2\ge1/K_0$ since $f$ has mean zero,
and likewise for $g$. Maximizing $f^\mathsf T A g$ gives
$1-\sigma_2(A)^2\ge1-\sigma_2(A)\ge1/K_0=n^{-1/1000}$, as in \eqref{cond}.
\end{proof}

Thus all entries in $[1,2]$ are allowed for large $n$. For even $n$,
put $K_0=n^{1/1000}$ on two equal diagonal blocks and $1$ elsewhere.
After scaling, $\sigma_2=(K_0-1)/(K_0+1)\to1$. A cross ratio of $K_0^2$
prevents further scaling from reducing the entry ratio below $K_0$.
The theorem also covers $d$-regular bipartite graphs with $d\ge n^{499/500}$
whose biadjacency matrix divided by $d$ satisfies the gap condition.

\subsection{Individual coefficients}
Now let $X=(X_{ij})$ consist of distinct indeterminates. For an integer
table $m=(m_{ij})\ge0$ write
\[
 N_\pi(m)=[X^m]\per(X^\pi),\qquad N_0(m)=[X^m](\per X)^M .
\]
The first counts perfect matchings of the lift that use position
$ij$ exactly $m_{ij}$ times. The second counts ordered lists of $M$
permutations whose matrices sum to $m$. We require each row sum
and column sum of $m$ to be $M$, since otherwise both counts vanish.
Then $N_0(m)>0$ by repeated application of Hall's theorem. Put $y=m/M$.

\begin{theorem}\label{coeff}
For all sufficiently large $n$, suppose $y$ satisfies \eqref{cond}
in place of $A$. Put $T_0=n^{31/10}\log M$. If
\begin{equation}\label{masscond}
 M\ge n^{17/4},\qquad
 \alpha=\frac1M\sum_{0<m_{ij}<T_0}m_{ij}\le n^{-21/10},
\end{equation}
then every assignment of permutations satisfies
\begin{equation}\label{ctarget}
  \frac{N_\pi(m)}{N_0(m)}
              \le\exp\big(-10^{-7}\J_y(\pi)\big).
\end{equation}
Equality $N_\pi(m)=N_0(m)$ holds exactly for lifts trivial on the
positions with positive counts.
\end{theorem}

\begin{corollary}\label{windows}
For all sufficiently large $n$, \eqref{ctarget} holds in both
of the following ranges.
\begin{enumerate}
\item $M\ge n^{17/4}$ and
$M n^{-1-1/1000}\le m_{ij}\le M n^{-1+1/500}$ at every position.
\item $M\ge n^{29/4}$ and $y$ satisfies \eqref{cond}.
\end{enumerate}
\end{corollary}
\begin{proof}
In the first range $y$ is a mixture of the uniform matrix with
weight $n^{-1/1000}$ and another doubly stochastic matrix.
Hence $\sigma_2(y)\le1-n^{-1/1000}$. We have
$M n^{-1-1/1000}\ge T_0$ since $M/\log M$ increases.
In the second range
$\alpha\le n^2 T_0/M\le n^{-43/20}(29/4)\log n$.
\end{proof}

For example, with $n\mid M$ let all counts be $q=M/n$. In the second
range one may replace a two by two block by
$\left(\begin{smallmatrix}1&2q-1\\2q-1&1\end{smallmatrix}\right)$
or by $\left(\begin{smallmatrix}0&2q\\2q&0\end{smallmatrix}\right)$.
Any number of such changes on disjoint row and column sets is
allowed. After division by $M$ both the maximum entry and the operator
norm of the perturbation are at most $2/n$. Another example is
$m=(M/d)B$ for a $d$-regular zero-one matrix $B$, with $d\mid M$,
$M\ge n^{17/4}$ and $B/d$ satisfying \eqref{cond}.

Both comparisons also apply block by block after permuting rows
and columns. For a direct sum of square blocks the scalar ratio factors, and for
a block diagonal table the zero exponents force its coefficient
ratio to factor as well. Each block must meet the hypotheses at
its own order, including the large-order threshold, with the same
$M$ for every block. The separate deficits add in the exponent.
Indeed the permutations can be relabelled independently on each
block. Their sum bounds the full deficit since
$\log(1+\sum_i d_i)\le\sum_i\log(1+d_i)$ for $d_i\ge0$.

The two theorems put hypotheses on different objects. In
Theorem~\ref{thm} they concern a numerical matrix. In
Theorem~\ref{coeff} they concern the exponents of one monomial.
In particular, evaluating at the all-ones matrix leaves the individual
coefficients undetermined.

\subsection{Earlier work and proof strategy}
Vontobel \cite[Conjectures~51 and~52]{vontobel} proposed both
comparisons on average over $M$-lifts and, more strongly, for each
lift. Theorems~\ref{thm} and~\ref{coeff} address the individual
comparisons. Vontobel proved the scalar case for the all-ones matrix.
For $M=2$, Csikv\'ari's argument applies at every order in Lelarge's
weighted form \cite[extended version, proof of Proposition~8]{lelarge}.
Smarandache and Haenggi proposed a coefficientwise proof of the
scalar bound \cite[Theorem~2]{shconf}, \cite[Theorem~21]{sh}.
Huang, Kashyap and Vontobel \cite[preprint, p.~3, Theorems~3--4]{hkv}
prove both averaged comparisons and note that the proof in \cite{sh}
is incomplete.

The short traces in our proof are related to the determinant in
McCullagh's permanent approximation \cite{mc}. Even when the base
has a singular gap, the lift can have many singular values equal
or close to one. A uniform additive error per sheet could exceed
the entire loss from changing just one entry in two sheets. We
compare traces directly and charge errors to the part remaining
after near copies of the base are removed, and to the cost of
their connections.

There is an additional difficulty for coefficients. Write $p_\pi$
for the probability of the prescribed table when sampling a perfect
matching of $A^\pi$ proportionally to its weight. With positive
weights on the prescribed support, the exact comparison is
\begin{equation}\label{ratio}
 \frac{N_\pi(m)}{N_0(m)}
   =\frac{\per(A^\pi)}{(\per A)^M}\frac{p_\pi}{p_0}.
\end{equation}
Even at the mean of the trivial lift the second factor can exceed
one, as we show in Section~\ref{sec:example}. We retain the loss
from the first factor while restricting to the prescribed table.

Sections~\ref{sec:rect}--\ref{sec:integral} compare matching
entropies. The probability that a vertex is unmatched is its
\emph{vacancy probability}. Large correlations of vacancies locate
pieces close to individual sheets. Sections~\ref{sec:balance}
and~\ref{sec:assembly} control the simultaneous constraints for
joining the pieces and prove the scalar theorem with an extra
weight on selected edges. Sections~\ref{sec:phase}--\ref{sec:rare}
estimate local probabilities on the pieces. We reverse alternating
cycles to bound the characteristic function and separate rare
counts by comparison with Poisson coefficients.
Section~\ref{sec:extract} proves the coefficient theorem.
Section~\ref{sec:example} gives examples attaining the order of
the loss in both theorems.

\setlength{\abovedisplayskip}{9pt plus 2pt minus 4pt}
\setlength{\belowdisplayskip}{9pt plus 2pt minus 4pt}
\section{The remaining rectangle}\label{sec:rect}

To allow a small change of weights in the coefficient proof, we
prove the scalar estimate with a little room in its hypotheses. Put
\begin{equation}\label{parameters}
 r=2n^{1/1000},\quad x=\log n,\quad b=r^2/n,\quad
 L=2\lceil r x^2\rceil,\quad \gamma=r^3/n,\quad t_*=1-\gamma/4 .
\end{equation}
Through Section~\ref{sec:assembly} we assume that $A$ is doubly
stochastic with
\begin{equation}\label{wider}
       \max_{ij}A_{ij}\le b,\qquad\delta=1-\sigma_2(A)^2\ge1/r.
\end{equation}
In particular $n=(r/2)^{1000}$ and $L=o(r^{3/2})$. Unless specified
otherwise, all asymptotics are as $n\to\infty$ with constants and
little-oh coefficients independent of $A,M,W$ and the rectangle.
Table~\ref{scales} lists the parameters used in the scalar proof.

\begin{table}[ht]
\centering
\small
\caption{Bounds used in the comparison of permanents.}
\label{scales}
\vspace{0.45em}
\renewcommand{\arraystretch}{1.12}
\begin{tabular}{@{}lll@{}}
\toprule
Quantity & Value or bound & Section\\
\midrule
Entry bound and opening probability & $b=r^2/n,\ \gamma=r^3/n$ & \ref{sec:open}\\
Walk length and integration endpoint & $L=2\lceil r x^2\rceil,\ t_*=1-\gamma/4$ & \ref{sec:open}--\ref{sec:integral}\\
Truncation and perturbation size & $h=r^{-140},\ \lambda=r^{-14}$ & \ref{sec:mix}\\
Vacancy window, $u=1-t$ & $r^{12}\le nu\le r^{100}$ & \ref{sec:peak}--\ref{sec:integral}\\
Admissibility bounds on missing vertices and boundary & $\le r^{110}$ each & \ref{sec:peak}, \ref{sec:assembly}\\
Outside weight per vertex of a piece & $\tau=r^{-150}$ & \ref{sec:balance}--\ref{sec:assembly}\\
Missing vertices and outside weight per piece & $h'_a\le r^{261},\ D_a\le r^{262}$ & \ref{sec:assembly}\\
Cutoff for the number of external endpoints & $k_0=r^{320}$ & \ref{sec:assembly}\\
Log error per deletion with full or reduced weights & $r^{-670},\ r^{-145}$ & \ref{sec:assembly}\\
\bottomrule
\end{tabular}
\end{table}

An undirected edge sum counts an edge once. Matrix powers and traces
of a bipartite array $D$ use its symmetric adjacency matrix
$\bip{D}$, denoted by the same letter when the meaning is clear.
Write
\[
 \T(D)=\frac12\sum_{j=1}^L\frac{\tr(D^j)}j,\qquad
 \Lambda=n+\log\per A,\qquad
 \Psi=\frac12\int_0^{t_*}\frac{t^{L+1}}{1-t}\,dt .
\]

Take any rectangle $Y$ of $W$ by retaining some row and column copies,
in total $2n\mu$ vertices. At each vertex $i$ split the missing row
sum $t_i=1-\sum_j Y_{ij}$ into choices $c$ of weights $\omega_{ic}$
summing to $t_i$. Each choice has a label $a(i,c)$, and distinct
choices may carry the same label. A record consists of an internal
matching and one choice at each vacant vertex. Its mass under
$\nu_0$ is the product of the weights used, multiplied by
$\exp(\sum_e Y_e)$. We write $\nu_0(f)$ for the integral of $f$
against this finite measure. For nonnegative bonuses $l_{ic}$ per
choice and $l_e$ per internal edge, let $L_{\rm tot}$ be the sum
of the bonuses used and put
\[
 \Delta=\sum_{i,c}\omega_{ic}(e^{2l_{ic}}-1)+\sum_e Y_e(e^{2l_e}-1).
\]

A \emph{partial sheet} has at most one copy of each of the $2n$
base vertices. Its boundary is the total weight of edges to its
complement in the entire lift. Call it \emph{admissible} if at most
$r^{110}$ base vertices are missing and the boundary is at most $r^{110}$.

\begin{proposition}\label{rectangle}
Suppose the rectangle contains no admissible partial sheet. Then
\begin{align}
 \Lambda &\ge \T(A)+\Psi-o(1),\label{rectanglea}\\
 \log\nu_0(e^{L_{\rm tot}})&\le\T(Y)+\mu(\Psi-2\log r)+\Delta/2.\label{rectangleb}
\end{align}
The first bound holds for every base satisfying \eqref{wider}.
If each base vertex $i$ has at most $\mu+h_i$ copies in the rectangle,
with $h_i\ge0$ and $H=\sum_i h_i$, then
\begin{equation}\label{rectanglec}
 \log\nu_0(e^{L_{\rm tot}})\le\mu(\Lambda-0.0019x)+bHx+\Delta/2 .
\end{equation}
\end{proposition}

Indeed, a closed walk in the base has at most one lift from a given
start. Each diagonal entry of a positive even power of the base
adjacency matrix is at most $b$. The excess copies therefore add at
most $bH$ to each even trace. Odd traces vanish, so
\[
 \T(Y)-\mu\T(A)\le\frac{bH}{4}\sum_{j=1}^{L/2}\frac1j\le bHx .
\]
Combining \eqref{rectanglea} and \eqref{rectangleb} now gives
\eqref{rectanglec}, since $2\log r=0.002x+2\log 2$.
For the empty rectangle $\nu_0$ consists of one empty record.

\section{Entropy and the transport of vacancies}\label{sec:entropy}

Use any finite bipartite graph. Write $P$ for symmetric edge marginals
of a random matching, with vacancy probabilities $q_i=1-\sum_k P_{ik}$.
All nonnegative edge arrays with row sums at most one are feasible.
Indeed, at a nonintegral extreme point the fractional edges would
contain an even cycle or a path between leaves of a forest. In the
second case the endpoints have slack. Alternating perturbations in
both directions contradict extremality. Define
\begin{equation}\label{entropy}
 \F(P)=H_{\max}(P)+\sum_e P_e\log P_e+\sum_i q_i\log q_i+\sum_e P_e,
\end{equation}
where $H_{\max}$ is the maximum Shannon entropy with these marginals,
and $0\log0=0$. Write $\F(F)$ for the same expression with the actual
entropy of a random matching $F$ when its law is specified.

Put $D(z\mid w)=z\log(z/w)-z+w$ with the usual limiting conventions.
For a law on rectangle records let $X_e,p_{ic}$ be the internal and
choice marginals, respectively. Put
\[
 \D=\sum_e D(X_e\mid Y_e)+\sum_{i,c}D(p_{ic}\mid\omega_{ic}).
\]
We only need laws with finite $\D$. Grouping choices at the same
vertex can only decrease $\D$. For fixed marginals the largest
entropy is obtained by a maximum entropy internal matching and
independent conditional choices in the given proportions at vacant
vertices. Substitution in the finite entropy variational formula
gives $\log\nu_0(1)=\sup(\F(X)-\D)$. In fact
$\sum_{i,c}p_{ic}=2n\mu-2\sum_e X_e$, and the corresponding identity
for the weights cancels the normalization. By
$2pl\le D(p\mid u)+u(e^{2l}-1)$ for both types of marginals we have
\begin{equation}\label{gibbs}
    \log\nu_0(e^{L_{\rm tot}})\le \sup_{X,p}(\F(X)-\D/2)+\Delta/2 .
\end{equation}

\begin{lemma}\label{transport}
On the support of $P$, when all $q_i>0$, there is a symmetric matrix
$K$ with $K_{ii}=1$, $K_{ij}\ge0$ and $\sum_j K_{ij}q_j=1$, such that
\begin{align}
 \partial_{P_{ik}}\F &=\log(1+K_{ik})\qquad(ik\text{ an edge}),\label{derivative}\\
 K_{ij}&=\one_{\{i=j\}}+(PK)_{ij}+\sum_k E_{ik;j},
             \qquad E_{ik;j}=-E_{ki;j},\label{trans}\\
 |E_{ik;j}|&\le \frac{P_{ik}}{1+K_{ik}}
 \left(K_{ik}|K_{ij}-K_{kj}|+2\sqrt{K_{ik}K_{ij}K_{kj}}\right).
 \label{transb}
\end{align}
If $\max_i\sum_k P_{ik}K_{ik}/(1+K_{ik})\le g\le10^{-4}$, then
\begin{equation}\label{upperK}
                       K\le(1+10\sqrt g)(I+PK)
\end{equation}
entrywise. If all off-diagonal entries of $K$ are at most $g$, the
reverse bound with $1-10\sqrt g$ also holds.
\end{lemma}

\begin{proof}
Discard zero entries. Positive edge and vacancy marginals give an
interior point, so there is a feasible law charging every matching
by mixing in a small uniform component. The maximum entropy law
also has full support. Multipliers give positive edge weights $w_e$
with probabilities proportional to products of weights. Its marginal
map in log weights has positive definite Jacobian, the covariance
of edge indicators, by the empty and singleton matchings. Thus
$\partial_{P_e}H_{\max}=-\log w_e$. On a segment ending on the
boundary we have continuity by concavity and compactness.

Allow vacancy weights $d_i>0$, initially one. Let $Z$ be the matching
sum, $f=\log Z$, $s_i=\pm1$ the shore signs, and $a_i=f_i=q_i/d_i$
where subscripts denote derivatives in $d$. Define
\[
 K_{ij}=-s_is_j f_{ij}/(a_i a_j),\quad
 U_{ikj}=s_i s_k s_j f_{ikj}/(a_i a_k a_j),\quad
 B_{ik}=w_{ik}a_i a_k .
\]
Multi-affinity gives $K_{ii}=1$. Changing $d_j$ to $d_j e^{s_j t}$
for all $j$ leaves every probability unchanged since the difference
of the two vacancy counts is fixed. Differentiating $q_i$ gives
$\sum_j K_{ij}q_j=1$. For an edge,
$P_{ik}=w_{ik}(\partial_i\partial_k Z)/Z=B_{ik}(1+K_{ik})$,
which proves \eqref{derivative} at $d_i=1$.

We give the sign and third derivative argument for completeness.
On each induced graph define $G(z)=(\prod_i s_i)Z((s_i z_i)_i)$,
using the product only over its remaining vertices. Thus each
matching has edge weights $-w_e$ and vacancy weights $z_i$.
For all $z_i$ in the open upper half-plane, $G$ is nonzero and
$G/G_{-i}$ lies in that half-plane. Here $-i$ means deletion, and
the induction uses
$G/G_{-i}=z_i-\sum_k w_{ik}/(G_{-i}/G_{-i,-k})$.
Fix all but two variables at real values. In
$G=a+b'z_i+c'z_k+d'z_i z_k$ we have $b'c'-ad'\ge0$.
Otherwise solving for $z_k$ puts a zero in the upper half-plane for
both variables, persisting after a small upward perturbation of the
fixed coordinates. Hence $A_{ik}=-\partial_{z_i z_k}\log G\ge0$
at real points where $G\ne0$, interpreted as logarithmic derivatives.
Evaluate at $z_i=s_i d_i$. For three distinct indices change $z_j$
by $v$. The polynomial $G_iG_k-GG_{ik}$ divided by the original
$G^2$ becomes
\[
 A_{ik}(1+cv)^2-u v(1+cv)+A_{ij}A_{kj}v^2,
 \quad c=\partial_{z_j}\log G,\quad u=\partial_{z_i z_k z_j}\log G .
\]
Its nonnegativity gives $u^2\le4 A_{ik}A_{ij}A_{kj}$.
Repeated indices follow by differentiating $f_{ii}=-a_i^2$.
Thus $K\ge0$ entrywise and $|U_{ikj}|\le2\sqrt{K_{ik}K_{ij}K_{kj}}$.

Differentiate $1=d_i a_i+\sum_k w_{ik}(a_i a_k+f_{ik})$ in $d_j$
and multiply by $s_i s_j/a_j$. Since $s_k=-s_i$ along each edge,
\[
 0=\one_{\{i=j\}}-q_i K_{ij}
   +\sum_k B_{ik}(K_{kj}-K_{ij}-s_i U_{ikj}).
\]
Substitute $q_i=1-\sum_k B_{ik}(1+K_{ik})$. The terms
$\sum_k B_{ik}K_{ij}$ cancel. Writing
$B_{ik}K_{kj}=P_{ik}K_{kj}-B_{ik}K_{ik}K_{kj}$ gives
\eqref{trans} with
\[
    E_{ik;j}=B_{ik}\{K_{ik}(K_{ij}-K_{kj})-s_i U_{ikj}\}.
\]
The terms in $U$ have absolute sum at most
$2\sqrt{g K_{ij}(PK)_{ij}}$ by Cauchy--Schwarz. For the upper
bound discard $-\sum_k B_{ik}K_{ik}K_{kj}$ and move the terms in
$K_{ij}$ to the left. For the lower bound the discarded sum has
magnitude at most $g(PK)_{ij}$ under the additional hypothesis.
\end{proof}

\section{Opening many disjoint alternating paths}\label{sec:open}

The entropy integral will stop before the perfect matching boundary.
Merely rescaling every marginal by $t_*$ can cost order $n\gamma$ per
sheet. We need a cost of order $\log(n\gamma)$ with a controlled constant.

\begin{proposition}\label{opening}
For every rectangle and marginals as in \eqref{gibbs}, there are
matching marginals $Z$ on that rectangle such that, with $s=(L+1)\gamma$
and $p_i=1-\sum_j X_{ij}$,
\begin{align}
 (1-s)X\le Z\le X+sY,\qquad
 1-\sum_jZ_{ij}&\ge\max(\gamma/2,(1-s)p_i),\label{Z}\\
 \F(X)&\le\F(Z)+(6.6+o(1))\mu\log r+o(\D).\label{cost}
\end{align}
Here and below $o(\D)$ means $\D$ times a uniform $o(1)$.
\end{proposition}

\subsection{The square construction}
Let $B$ be a doubly stochastic matrix of order $N$ with entries at
most $b$. Suppose for every partial permutation matrix $G$,
\begin{equation}\label{kernel}
    R_G=(BG^{\mathsf T})^L B,\qquad
               \max_{ij}(R_G)_{ij}\le(1+1/r)/n .
\end{equation}
Take a random perfect matching $F$ supported on $B$, with any law.
Given $F$, independently from each row propose with probability $\gamma$
a walk $i_0,\ldots,i_L$ starting there with transition $BF^{\mathsf T}$.
Discard every walk with a repetition and every walk intersecting
another proposal. Let $\mathcal A$ be the surviving family, of size $k$.
Replace the matching along each surviving walk by
$i_j\mapsto F(i_{j+1})$ for $j<L$, leaving row $i_L$ and column
$F(i_0)$ vacant. Call the result $G$ and denote its vacant rows
and columns by $V_{\rm r}$ and $V_{\rm c}$, respectively.

With $\xi=10(L+1)^2(b+\gamma)$ we have, conditionally on $F$,
\begin{equation}\label{collision}
 \gamma(1-\xi)\le\Prb(v\text{ vacant}\mid F)\le \gamma,\qquad
            N\gamma(1-\xi)\le\E(k\mid F)\le N\gamma .
\end{equation}
Indeed the expected arrivals at each time and place equal $\gamma$.
Another proposal hits a specified walk with probability at most
$(L+1)^2\gamma$ after summing over starts. Each pair of times agrees
with probability at most $b$. For a specified end, sum over all
starts and reverse the walk using the transposed transition.

Let $U_+$ and $U_-$ be the sums of log weights of the inserted
and removed edges. Full proposal entropy plus expected log walk
weight is $N H_2(\gamma)$ where $H_2$ is binary entropy. Specifying the
discarded starts costs at most $N H_2(\gamma\xi)$ by concavity. Given
these starts, the product walk law bounds the cost of specifying
discarded walks by their expected negative log weight, by relative
entropy. Hence
\begin{equation}\label{forward}
 H(\mathcal A\mid F)+\E U_+\ge N\gamma(1-\log \gamma)-o(N/n).
\end{equation}
Here $N\gamma^2+N H_2(\gamma\xi)=o(N/n)$.

\subsection{Reverse walks}
A reverse record $\mathcal R$ reads from each vacant row the removed
edges in reverse order, moving back along the current matching
between them and ending at a vacant column. The two descriptions
$(F,\mathcal A)$ and $(G,\mathcal R)$ determine each other. Dropping
disjointness still requires a bijection between the vacant sets, so
\[
 H(\mathcal R\mid G)+\E U_-\le\E\log\per (R_G)_{V_{\rm r},V_{\rm c}}.
\]
Indeed the reverse walk for $i_0,\ldots,i_L$ starts at $i_L$,
chooses column $F(i_L)$ with its $B$ weight and follows $G$ back
to row $i_{L-1}$. It ends by choosing $F(i_0)$. The product of
its $L+1$ weighted choices is exactly the removed weight.
Summing with disjointness dropped gives the displayed permanent
bound by the finite entropy variational formula. No ordering
factor occurs since the vacant rows specify the starts.

We claim
\begin{equation}\label{hits}
 \E\sum_{i\in V_{\rm r}}\sum_{j\in V_{\rm c}}(R_G)_{ij}
          \le N\gamma^2+O(N\gamma/n).
\end{equation}
First use $R_F$ and all proposed starts and ends with multiplicity.
For different proposals independence and double stochasticity give
at most $N\gamma^2$. Endpoints from the same proposal cost at most
$(1+1/r)N\gamma/n$ by \eqref{kernel}.
For the change to $R_G$, let $S$ be all visited rows, including
discarded walks. Until the first visit to $F(S)$ in the first $L$
column choices the kernels agree. Start with unit mass at each
vacant row. To bound the mass making a first hit, enlarge the set
of starts to all proposed ends, counted with multiplicity. We can
now condition on $F$ and on one proposal without conditioning on
its survival. Run an independent $BF^{\mathsf T}$ walk from its
end. At each positive time the chance of hitting its own proposal
is at most $(L+1)b$, since every positive power has entries at
most $b$. The other proposals are independent of this walk and
contribute at most $(L+1)\gamma$ by summing arrivals at each time.
Summing over the first $L$ steps and the proposals bounds the
expected mass of first hits by $N\gamma L(L+1)(b+\gamma)$.

For the final step, $V_{\rm c}$ is contained in the images under $F$ of
all proposed starts, an independent $\gamma$-sample $J_0$ conditional on
$F$. For $Z_i'=\sum_{j\in J_0}B_{ij}$,
$\E(e^{Z_i'/b}\mid F)\le\exp((e-1)\gamma/b)$ by convexity on $[0,1]$.
Thus $\Prb(Z_i'>n^{-3/4})\le n^{-10}$ for large $n$.
Let $m_i$ be the mass at row $i$ just before the final step of the
$G$ walk that has already hit $F(S)$. Here we use the original
vacant rows as starts. Sub-stochasticity gives $m_i\le1$ and
$\sum_i m_i$ is at most the mass of first hits. Pointwise,
\[
 \sum_i m_i Z_i'\le n^{-3/4}\sum_i m_i
                     +\sum_i\one_{\{Z_i'>n^{-3/4}\}} .
\]
Thus even with the dependence between $m_i$ and $J_0$, the extra
contribution in expectation is at most
\[
       N n^{-10}+n^{-3/4}N\gamma L(L+1)(b+\gamma)=o(N\gamma/n).
\]
This proves \eqref{hits} without a union bound depending on $N$.

For a $k$ by $k$ nonnegative matrix $D'$ bounded by $\alpha \gamma$
entrywise, set $c_\alpha=\int_0^1 p/(p+\alpha)\,dp$. Then
\begin{equation}\label{predict}
 \log\per D'\le k(\log \gamma-1)+k\alpha(1+\log(1+1/\alpha))
                +c_\alpha\left(\sum_{ij}D'_{ij}/\gamma-k\right).
\end{equation}
Read a weight-proportional permutation in the order of independent
uniform row times. Predicting with weights proportional to the
available entries bounds the contribution of each row to entropy
plus log weight by the expected log available sum. Given the
permutation and time $1-p$, every other column remains with probability
$p$. Jensen's inequality gives an upper bound
$\log \gamma+\int_0^1\log(p\sum_j D'_{ij}/\gamma+\alpha)\,dp$.
Take the tangent in the row sum ratio at one and use
$\int_0^1\log(p+\alpha)\,dp=\log(1+\alpha)-1+\alpha\log(1+1/\alpha)$.
Zero permanent and the empty matrix are immediate. The same proof
works with any positive reference scale in place of $\gamma$.

Apply \eqref{predict} with $\alpha=(1+1/r)/(n\gamma)$ and use
\eqref{collision}, \eqref{hits} to obtain
\[
 H(\mathcal R\mid G)+\E U_-
 \le N\gamma(\log \gamma-1)+(1+o(1))(N/n)\log(n\gamma).
\]
If $\LL_B(F)=H(F)+\E\sum_{e\in F}\log B_e$, the bijection gives
\[
 \LL_B(F)+H(\mathcal A\mid F)+\E U_+
       =\LL_B(G)+H(\mathcal R\mid G)+\E U_- .
\]
Let $P,Q$ be the marginal matrices of $F,G$ and let $D(P\mid B)$
denote the sum of the entrywise divergences. By counting visits at
each time before discarding walks,
$(1-s)P\le Q\le P+\gamma LB$. Directly from \eqref{entropy},
\[
 \LL_B(F)=\F(F)-N-D(P\mid B),\quad
 \LL_B(G)=\F(G)-N+2\E k-\sum_i q_i\log q_i-D(Q\mid B),
\]
where the $q_i$ are the vacancies of $G$ on both shores. The sum
$\sum q_i\log q_i$ is $2N\gamma\log \gamma+o(N/n)$ by \eqref{collision}.
In the difference of the reverse and forward entropy bounds, the
leading term $2N\gamma(\log\gamma-1)$ cancels against
$2\E k-\sum_i q_i\log q_i$ up to $o(N/n)$. Consequently
\begin{equation}\label{sqopen}
 \F(F)\le\F(G)+(1+o(1))(N/n)\log(n\gamma)+o(D(P\mid B)).
\end{equation}
For clarity, the decrease in $D(P\mid B)$ is at most
$o(D(P\mid B))+o(N/n)$. On a positive entry let $z=P_e/B_e$,
$z'=Q_e/B_e$, so $|z-z'|\le s(1+z)$. For $\phi(z)=z\log z-z+1$,
the possible decrease outside $[1/2,2]$ is $O(s\log(1/s)\phi(z))$
by integrating $\log z$. Inside, the tangent gives
$O(s\sqrt{\phi(z)})$. After weighting and summing, the latter
costs $O(s\sqrt{N D(P\mid B)})\le n^{-1/10}D(P\mid B)+O(n^{1/10}s^2 N)$,
as required.

\subsection{Returning to a rectangle}
\begin{proof}[Proof of Proposition~\ref{opening}]
For $l$ rows and $k$ columns of $Y$, repeat the rectangle $a$ times
on the diagonal, $a$ a multiple of ten. Take
$N=11a(l+k)/10$, with $d=N-al$ auxiliary rows and $c=N-ak$
auxiliary columns. The empty rectangle is immediate. Complete $X$
to $P$ by sending each original row deficit $p_i$ uniformly to the
$c$ columns, each original column deficit uniformly to the $d$ rows,
and using
\[
 \Lambda_X/(dc),\qquad \Lambda_X=N-a(l+k)+a\sum_e X_e
\]
on the auxiliary block. Complete $Y$ to $B$ the same way.
Both completions are doubly stochastic, with $\Lambda_X,\Lambda_Y\ge N/11$.
All auxiliary entries are at most $11/N$ by their equal distribution.
Also $D(P\mid B)=O(a\D)$, since outside the auxiliary block we
use grouped deficits, and inside it
\[
 D(\Lambda_X\mid\Lambda_Y)\le
 (\Lambda_X-\Lambda_Y)^2/\Lambda_Y,\qquad
 \left(\sum_e(X_e-Y_e)\right)^2\le 2(l+k)\D .
\]
The latter follows by splitting a difference of squares and using
$(\sqrt z-\sqrt w)^2\le D(z\mid w)$.

Take independent maximum entropy matchings in the original blocks
and extend each realization uniformly to a perfect matching $F$.
All used auxiliary entries have positive reference weight by finite
divergence and the positive bottom block. Symmetry gives
marginals $P$. If $j$ auxiliary-to-auxiliary pairs are used, there
are $d!c!/j!$ completions, $j\ge N/11$, $\E j=\Lambda_X$ and
$\Var j=O_{l,k}(a)$. Thus $\F(F)=a\F(X)+o(a)$ as $a\to\infty$
at fixed original input. Indeed the entropy and log weight terms
in the difference contribute
\[
 \E\log\frac{d!c!\Lambda_X^j}{d^d c^c j!}
       =-N+a\sum_e X_e+o(a)
\]
by Stirling's formula, cancelling the linear terms.

We verify \eqref{kernel}. With $V$ the repeated internal rectangle
padded with zeros, let $z\ge0$, $\|z\|_1\le1$. Group input coordinates
by base column and let $u_j$ be the Euclidean norm of group $j$,
including all repetitions. By the permutation property the norm of
output group $i$ under $V$ is at most $(Au)_i$. With
$\delta=1-\sigma_2(A)^2$ and $\sum u_j\le1$ this gives
\[
 \|Bz\|_2^2\le(1-\delta)\|z\|_2^2+\delta/n+33/N ,
\]
since $(B-V)z$ is bounded by $11/N$ entrywise. The transpose
satisfies the same estimate. Inserting partial permutations never
increases either norm. After at least $L/2$ applications the squared
norm is at most $1/n+(1-\delta)^{L/2}+33/(N\delta)$.
Cut the product in \eqref{kernel} in the middle and use Cauchy--Schwarz
from its two ends. Since $\delta L/2\ge x^2$, for sufficiently large
$n$ and then sufficiently large $a$, \eqref{kernel} holds and
$\max B_{ij}\le b$.

Apply \eqref{sqopen}. By permutation symmetry of the repetitions the
internal marginals of $G$ are identical in all blocks, say $Z$.
The bounds on $Q$, including its auxiliary entries, and
\eqref{collision} give \eqref{Z}. We have $\F(G)\le\F(Q)$.
Deleting all auxiliary entries of $Q$ gives $a\F(Z)$ by independence
at the entropy maximum. Restore them linearly. Vacancies stay at
least $\gamma/2$, auxiliary entries are at most $22/N$, and
$\sum_j K_{ij}\le2/\gamma$. Thus by \eqref{derivative} the total cost
is at most $44/\gamma$, using continuity at zero entries. Fix the
original input, including $n$, and divide by $a$. The restoration
cost $44/(a\gamma)$ then tends to zero as $a\to\infty$. Take a
convergent subsequence of $Z$ and use upper semicontinuity of
maximum entropy by compactness. Only the errors uniform in $N$
remain in the resulting bound.
Since $N/(na)=2.2\mu$ and $\log(n\gamma)=3\log r$, this proves
\eqref{cost}.
\end{proof}

\section{Mixing up to a small vacancy probability}\label{sec:mix}

Fix $X,p$ as in \eqref{gibbs}. For a vertex $i$ let
\[
 d_i^*=\sum_k(\sqrt{X_{ik}}-\sqrt{Y_{ik}})^2+
             (\sqrt{p_i}-\sqrt{t_i})^2,\qquad
 \mathcal E=\{i:d_i^*>r^{-10}\}.
\]
Thus $\sum_i d_i^*\le2\D$ and $|\mathcal E|\le2r^{10}\D$.
Truncate $Z$ from Proposition~\ref{opening} by setting entries
larger than $h=r^{-140}$ to zero to get $Z^0$. Put
\begin{equation}\label{regularize}
 X'=Z^0/t_*,\quad v=\sum_{j=0}^{L+2}(X')^j\one_{\mathcal E},\quad
 \lambda=r^{-14},\quad T_{ik}=X'_{ik}(1-\lambda(v_i+v_k)).
\end{equation}
The row sums of $X'$ are at most one. Consequently
$\|v\|_\infty\le L+3$ and $\lambda\sum_i v_i\le\lambda(L+3)|\mathcal E|=o(\D)$.
We use two exceptional sets
\[
 H_1=\{i:v_i\ge r^{-30}\},\qquad H_2=\{i:v_i\ge r^{-120}\}.
\]
Thus $|H_1|=O(r^{42}\D)$ and $|H_2|=O(r^{132}\D)$.
The larger set is used only for the starting point of a long walk.

\begin{lemma}\label{mix}
For $P=tT$, $0\le t\le t_*$, $u=1-t$ and $q_i=1-\sum_k P_{ik}$,
\begin{align}
 q_i&\ge\max(u,\lambda v_i,(1-s)p_i),&
 \sum_{k:Y_{ik}>4T_{ik}}Y_{ik}&=O(d_i^*),&
 t_i&\le4q_i+2d_i^*, \label{trim}\\
 \max T_{ik}&\le2h,&
 \sum_k|T_{ik}-Y_{ik}|&=O(r^{-5})\quad(i\notin \mathcal E).\label{trim2}
\end{align}
Moreover $\|T-Y\|_F^2=O(h(\D+n\mu s^2))$, with the Frobenius norm.
Writing $T_c$ for $T$ with rows and columns of $\mathcal E$ set to zero, we have
\begin{equation}\label{mixed}
    \max_{ik}(T_c^j)_{ik}\le(1+o(1))/n,\qquad L\le j\le L+2 .
\end{equation}
\end{lemma}

\begin{proof}
The bounds $q_i\ge u$ and $q_i\ge(1-s)p_i$ follow from the row
sums of $T$, $tT\le Z$ and \eqref{Z}. For the other bound, put
$\theta_i=\sum_k X'_{ik}\le1$. By \eqref{regularize},
$q_i\ge1-\theta_i+\theta_i\lambda v_i\ge\lambda v_i$,
since $\lambda v_i\le1$.
On untruncated edges $T_e\ge(1-o(1))X_e$, and on truncated edges
$X_e\ge Z_e-sY_e\gg Y_e$. This proves the exceptional mass bound
in \eqref{trim}. The deficit comparison follows by squaring
$\sqrt{t_i}\le\sqrt{p_i}+\sqrt{d_i^*}$.
The original row distance is at most $2\sqrt{d_i^*}$ by
Cauchy--Schwarz. Moving to $Z$ costs at most $2s$ per row, and
truncation removes $O(d_i^*)$. The remaining changes are
$O(\gamma+\lambda(L+3))$. For the squared norm, a retained entry satisfies
$X_e\le2h$, $|X'_e-X_e|\le Cs(X_e+Y_e)$, so its squared distance
to $Y_e$ is bounded by
$Ch((\sqrt{X_e}-\sqrt{Y_e})^2+s^2(X_e+Y_e))$.
For a removed entry the first term suffices. The final change to
$T$ has total mass $o(\D)$ and maximum at most $2h$.

On the accessible shore, entries of the base adjacency power differ
from $1/n$ by at most $b\sigma_2^{j-2}=o(1/n)$ after isolating the
first and last steps. Projection bounds $Y^j$ by the same upper
bound. Write $T_c\le Y+D'$ with $D'=(T_c-Y)_+$ of row and column
sums $O(r^{-5})$. In the power expansion bound one $Y$ by $b$ in
every mixed word. Their total per entry is at most
$b((1+Cr^{-5})^j-1)=o(1/n)$. The pure $D'$ power is negligible.
\end{proof}

\begin{lemma}\label{propagate}
For $K$ of Lemma~\ref{transport} at $P=tT$, and
$g(u)=100(r^{-15}+1/(nu))$, we have
\begin{align}
  \max_i\sum_k T_{ik}K_{ik}&\le g(u),\label{rowK}\\
  K_{ij}&\le g(u)\qquad(i\ne j,\ \{i,j\}\not\subseteq H_1).
\end{align}
For $j\notin H_2$ and $i\ne j$ we have the sharper bound
\begin{equation}\label{sharpK}
    K_{ij}\le (1+o(1))/(2nu)+O(Lh+r^{-106}).
\end{equation}
\end{lemma}

\begin{proof}
At $t=0$ we have $K=I$ by continuity, since
$w_{ik}=P_{ik}/(q_iq_k(1+K_{ik}))$ at unit vacancy weights.
Argue up to the first time of equality in \eqref{rowK}.
Then \eqref{upperK} applies with $a=1+10\sqrt{g(u)}$ and
$a^{L+2}=1+o(1)$ since $L/\sqrt{n\gamma}=o(1)$.
Start from $j\notin H_1$ using symmetry of $K$ and iterate
\eqref{upperK} for $L$ or $L+1$ steps, stopping on first hitting $\mathcal E$.
For $i\ne j$, the identity terms contribute $O(Lh)$ by
\eqref{trim2}. A stopped term $K_{ki}$ at $k\in \mathcal E$ is at most
$1/q_k\le1/\lambda$, so the contribution of hits is at most
$a^{L+1}v_j/\lambda=O(r^{-16})$, or $O(r^{-106})$ outside $H_2$.
For paths avoiding $\mathcal E$, average the two lengths. The two terminal
shores differ, so \eqref{mixed} and $\sum_k K_{ki}\le 1/u$ give
at most $(1+o(1))/(2nu)$. This proves the off-diagonal bounds
with room to spare for the first. For $k\in H_1$,
$q_k\ge r^{-44}$. Hence
$\sum_{k\in H_1} T_{ik}K_{ik}\le 2hr^{44}\sum_k q_k K_{ik}=2hr^{44}$.
Thus every row in \eqref{rowK} is strictly below $g(u)$ at the
putative first time.
\end{proof}

Returning from $t_*T$ to $Z^0$ costs $o(\D)$ in $\F$. Indeed,
concavity of the entropy bounds the excess over the tangent by
the sum of divergences of the new edge and vacancy marginals from
the old ones. Edge ratios are at most two on their common support
and vacancies decrease, so the sum is at most three times the total
edge increase. The tangent itself costs $O(\lambda\sum_i v_i)$ by
\eqref{derivative}, \eqref{rowK} and
$Z^0_{ik}-t_*T_{ik}\le2\lambda(v_i+v_k)T_{ik}$.
For restoring truncated entries, at fraction $w$ of the way each
endpoint vacancy is at least $(1-w)Z_e$. Thus by \eqref{derivative}
the cost per restored edge is at most $Z_e(1+\log(2/Z_e))$.
As $Z_e>r^{-140}$, $Y_e\le b=O(r^{-998})$ and $X_e\ge(1-o(1))Z_e$,
this is at most $D(X_e\mid Y_e)/5$ for large $n$
(the limiting coefficient ratio is at most $140/858$).
In particular
\begin{equation}\label{ready}
 \F(X)\le\F(t_*T)+(6.6+o(1))\mu\log r+\D/4 .
\end{equation}

\section{Locating a partial sheet from a large correlation}\label{sec:peak}

\begin{lemma}\label{peak}
If there is no admissible partial sheet in the rectangle, then for
each $u$ in the interval
\begin{equation}\label{window}
                   r^{12}\le nu\le r^{100}
\end{equation}
we have $\sum_i T_{ji}K_{ij}\le 0.8/(2nu)$ except at
$O(n r^{-38}\D)$ starting vertices $j$.
\end{lemma}

\begin{proof}
Set $e_i=d_i^*+\one_{\{i\in H_1\}}$. Fix $j\notin H_2$ and let
$z_i=2nuK_{ij}$ on the rectangle, extending by zero to the entire
lift. Assume $\sum_i e_i z_i\le r^{80}$. These exclusions have the
stated size, since $\sum_i e_i=O(r^{42}\D)$,
$\sum_j2nuK_{ij}\le2n$ and $|H_2|=O(r^{132}\D)$.
Suppose $\sum_i T_{ji}z_i>0.8$.

\smallskip\noindent
\emph{Concentration on a single copy.}
We have $\sum_i z_i\le2n$, $z_j=2nu$ and $z_i\le1+o(1)$ for
$i\ne j$, by \eqref{sharpK}. Thus $\|z\|_2^2=O(n)$.
Since $a-1=10\sqrt{g(u)}=O(r^{-6})$, \eqref{upperK} gives
\[
 z^\mathsf T(I-P)z\le (2nu)^2+(1-1/a)\|z\|_2^2=O(nr^{-6}).
\]
When applied to zero extensions, $P$ has zero rows outside the
rectangle. For any such vector $f$, \eqref{trim} implies
\begin{equation}\label{compareenergy}
 f^\mathsf T(I-W)f\le C\Big(f^\mathsf T(I-P)f+\sum_i d_i^* f_i^2\Big).
\end{equation}
Indeed the left side sums $Y_{ik}(f_i-f_k)^2$ over internal edges
plus $\sum_i t_i f_i^2$. Use $t>1/2$ on edges where $Y_{ik}\le4T_{ik}$
and charge exceptional edges to their endpoints. For $f=z$ the added
term is $O(r^{180})$.

At each base vertex $v$ sort the $M$ coordinates of $z$ in decreasing
order to get $z_v^\downarrow$, and let $\bar z$ be their mean over
the $2n$ vertices. Sorting minimizes paired squared distances.
The largest eigenvalue of the base symmetric adjacency matrix on
the orthogonal complement of constants is $\sigma_2(A)$. Therefore
\begin{equation}\label{sorting}
 \sum_v\|z_v^\downarrow-\bar z\|_2^2
 \le\frac{z^\mathsf T(I-W)z}{1-\sigma_2(A)}=O(nr^{-5}).
\end{equation}
We have $\sum_a\bar z_a\le1$. By \eqref{trim2} the peak inequality
persists up to $o(1)$ when $T$ is replaced by $Y$ since $T_{jj}=Y_{jj}=0$.
From $j$ at most one copy of each opposite base vertex is accessible.
Cauchy--Schwarz and \eqref{sorting} give
$0.8\le\bar z_1+O(\sqrt{bnr^{-5}})+o(1)$.
Discard the $O(nr^{-5})$ base vertices at distance more than
$0.02$ from $\bar z$. At every other base vertex one copy has value
above $0.77$ and all others have values below $0.23$.

\smallskip\noindent
\emph{Sharpening the boundary estimate.}
Clip $(z_i-0.35)/0.30$ to $[0,1]$, calling the result $f_i$.
Write $D_f=f^\mathsf T(I-P)f$ and $U_0=\{i:0.35\le z_i\le0.65\}$.
We first show
\begin{equation}\label{middle}
                        |U_0|=O(D_f+r^{80}).
\end{equation}
Only $O(r^{80})$ such vertices are in $H_1$. At the others
$(Pz)_i=z_i+o(1)$. In fact the absolute error in \eqref{trans}
after multiplication by $2nu$ is at most
\[
 g(u) z_i+\sum_k \frac{P_{ik}K_{ik}}{1+K_{ik}}z_k
                     +2\sqrt{g(u)z_i(Pz)_i}.
\]
The exceptional coordinate $j$ has $P_{ij}\le2h=o(1)$ and
$P_{ij}z_j=O(hr^{100})=o(1)$. All other $z_k$ are bounded, so
\eqref{rowK} suffices. Give any missing row mass the value zero.
By \eqref{trim2} the discarded base vertices receive mass
$O(bnr^{-5})+o(1)=o(1)$. Together with $j$ they thus contribute
$o(1)$ to both the mass and the mean.

The remaining values lie below $0.23$ or above $0.77$ and are at
most $1+o(1)$. Each range must receive mass at least $0.1$, counting
the missing mass in the lower range. Otherwise the mean would be
at most $0.33+o(1)$ or at least $0.693-o(1)$, whereas it is
$z_i+o(1)$ with $0.35\le z_i\le0.65$. The two ranges have clipped
values zero and one. Hence
\[
 \sum_k P_{ik}(f_i-f_k)^2+q_i f_i^2
       \ge 0.1\big(f_i^2+(1-f_i)^2\big)\ge0.05 .
\]
Summing over $i$ gives \eqref{middle} since the sum of the left
side over all vertices is at most $2D_f$.

Monotonicity and the Lipschitz constant of clipping yield
\begin{equation}\label{clip}
 0.30D_f\le f^\mathsf T(I-P)z
   =2nu f_j+\sum_{ik\text{ edge}}(f_i-f_k)\,2nu E_{ik;j}.
\end{equation}
The equality uses antisymmetry in \eqref{trans}, with one orientation
per edge. By \eqref{transb},
\[
 2nu|E_{ik;j}|\le P_{ik}
 \frac{K_{ik}|z_i-z_k|+2\sqrt{K_{ik}z_i z_k}}{1+K_{ik}}.
\]
Edges at $j$ cost $O(nu)$. Among the others, edges with both endpoints
in $H_1$ and differing clipped values touch one of $O(r^{80})$ vertices
in $H_1$ with $z_i>0.35$. On remaining edges the fraction is uniformly
$o(1)$ by Lemma~\ref{propagate}. Their total weight when $f_i\ne f_k$
is at most $|U_0|+D_f$, since away from $U_0$ a nonzero difference
is one in absolute value. Absorbing \eqref{middle} into \eqref{clip}
gives $D_f=O(r^{100})$.

By $f_i^2\le4z_i$ and \eqref{compareenergy} the full energy of
$f$ is $O(r^{100})$. The boundary of $S=\{i:z_i>1/2\}$ has this
same bound, by \eqref{middle} and the unit jumps off $U_0$.
Apply \eqref{sorting} to $\one_S$ in place of $z$. The squared
distance sum is now $O(r^{101})$. Most base vertices already have
exactly one selected copy, so the mean first coordinate tends to
one and all the others tend uniformly to zero. Each missing first
copy and each extra copy costs at least $1/2$ in squared distance.
Delete all extra copies. This increases the boundary by at most
their number and yields an admissible partial sheet, a contradiction.
\end{proof}

\section{Cancelling short walks and integrating the remainder}\label{sec:integral}

\begin{proof}[Proof of Proposition~\ref{rectangle}]
We will use Lemma~\ref{peak} at some starting vertices and a walk
expansion at the others. We have $\F(0)=0$. By \eqref{derivative}
and symmetry, $\frac{d}{dt}\F(tT)=\sum_i B_i(t)$, where
\[
 B_i(t)=\frac12\sum_j T_{ij}\log(1+K_{ji}).
\]
The factor $1/2$ counts each edge once. Fix $i$, use
$\log(1+K_{ji})\le K_{ji}$ and iterate \eqref{upperK} on the
first index of $K_{ji}$. With $a=1+10\sqrt{g(u)}$, averaging the
expansions of lengths $L$ and $L+1$ gives
\[
 B_i(t)\le
 \frac12\sum_{p=1}^L a^p t^{p-1}(T^p)_{ii}
 +\frac14\sum_{\ell=L}^{L+1}a^\ell t^\ell
                    \sum_k(T^{\ell+1})_{ik}K_{ki}.
\]
The extra diagonal term $(T^{L+1})_{ii}$ vanishes by bipartiteness.
Summing over $i$ and writing $\langle C,D\rangle=\tr(C^\mathsf TD)$,
we obtain
\begin{align}
 \frac{d}{dt}\F(tT)&\le J(t)+R(t),\label{decomp}\\
 J(t)&=\frac12\sum_{j=1}^L a^j t^{j-1}\tr T^j,\qquad
 R(t)=\frac14\sum_{j=L}^{L+1}a^j t^j\langle T^{j+1},K\rangle .
 \nonumber
\end{align}

The integral of $J(t)$ is at most $\T(Y)+o(\mu)+o(\D)$.
To see this, set $D_0=\sqrt{h(\D+n\mu s^2)}$. The cost of replacing
$T$ by $Y$ is
$O(L D_0(\sqrt{n\mu b}+D_0))=o(\mu)+o(\D)$.
Telescope each power, use Frobenius norms on the difference and
one other factor, and bound the remaining operator norms by one.
Integration supplies a factor at most $1/j$ before the bounded
multiplier $a^j$. Moreover
\[
 \int_0^{t_*}(a^{L+1}-1)\,dt
 =O\left(L\int_0^{t_*}\sqrt{g(1-t)}\,dt\right)=O(L r^{-15/2}).
\]
The cost of this multiplier on $Y$ is
$O(L^2 r^{-15/2}\mu nb)=o(\mu)$ since every positive even trace
is at most $2n\mu b$.

In $R(t)$, paths meeting $\mathcal E$ contribute at most
$O((L+2)|\mathcal E|h/u)$.
Fix the time and vertex of a visit. The two half paths have endpoint
mass at most one each, and at least one side has a positive step,
so its largest entry is at most $2h$. Use $\sum_i K_{ik}\le1/u$.
The integral is $o(\D)$. For paths avoiding $\mathcal E$, fix the
start $i$. The two lengths $L+1$ and $L+2$ end on opposite shores.
Consequently the bound $(1+o(1))/n$ from \eqref{mixed} lets us use
$\sum_k K_{ki}\le 1/u$ just once across both lengths. The remainder
per start is at most $(1+o(1))t^L/(4nu)$.

In \eqref{window}, Lemma~\ref{peak} gives $B_i(t)\le0.8/(4nu)$ at
each nonexceptional start. We may retain the nonnegative short
trace contribution there as well. The $O(nr^{-38}\D)$ exceptional
starts contribute at most $O(r^{-38}\D/u)$ from the long walks
avoiding $\mathcal E$, at integrated cost $O(r^{-38}\D x)=o(\D)$.
Since $t^L=1-o(1)$ uniformly in this window, its length $88\log r$
in $du/u$ saves $(8.8-o(1))\mu\log r$ over the unrestricted bound.
Also $\int_0^{t_*}(t^L-t^{L+1})\,dt/u\le1$. We obtain
\[
 \F(t_*T)\le\T(Y)+\mu\Psi-(8.8-o(1))\mu\log r+o(\D).
\]
Combining \eqref{ready} and \eqref{gibbs} leaves
$8.8-6.6=2.2$ times $\mu\log r$ before absorbing small errors.
This proves \eqref{rectangleb}.

For the lower bound, $\Lambda\ge\F(A)\ge\F(t_*A)$ by the entropy
formula at perfect marginals and \eqref{derivative}. Here we can
take $T=A$ without any modification. In Lemma~\ref{propagate}
there are no exceptional sets and vacancies equal $u$. The lower
version of \eqref{upperK} and $\log(1+K_{ij})\ge(1-g(u))K_{ij}$
off the diagonal give a lower bound of the form \eqref{decomp}
with $a=1-10\sqrt{g(u)}$ and an overall factor $1-g(u)$.
The integral of the short terms is at least $\T(A)-o(1)$, using
the same multiplier estimate and $O(\gamma Lnb)=o(1)$ for the omitted
interval. For the long terms, accessible entries of both base
powers are at least $(1-o(1))/n$ by the gap estimate of
Lemma~\ref{mix}. The relative error here is at most
$nb\,\sigma_2^{L-2}$. Using $\sum_k K_{ik}=1/u$ exactly, the
integral is at least $\Psi-o(1)$, since
$x(L\sqrt{g(\gamma/4)}+nb\,\sigma_2^{L-2})=o(1)$.
This proves \eqref{rectanglea}.
\end{proof}

\section{Simultaneous constraints on the boundary}\label{sec:balance}

Keep the finite measure $\nu_0$ of Section~\ref{sec:rect}. For
probabilities, expectations and variances of records use
\[
 h_0=\log\nu_0(1),\qquad \Prb_{\rm rec}=e^{-h_0}\nu_0 .
\]
Indeed $Y$ itself is feasible as a marginal matrix by
Section~\ref{sec:entropy}. Given a vacancy at $i$ with $t_i>0$,
choose $c$ with probability $\omega_{ic}/t_i$. This gives a law
supported on records of positive weight, so $\nu_0(1)>0$.

Let $C_a^0$ count vacant rows choosing label $a$ minus vacant
columns choosing it, and put $V_a=\Var_{\rm rec} C_a^0$.
Independently take Poisson counts on directed edges between distinct
labels, adding each count at its source and subtracting it at its
target. Write $C$ for the resulting vector and $\lambda_a$ for the
sum of means incident to $a$. Denote the joint probability law and
the corresponding finite measure by
\[
 \Prb=\Prb_{\rm rec}\otimes\Prb_{\rm Pois},\qquad
 \nu=\nu_0\otimes\Prb_{\rm Pois}=e^{h_0}\Prb .
\]

\begin{lemma}\label{concentration}
For every prescribed vector $z$,
\begin{equation}\label{prob}
 \Prb(C=z)\le\prod_a(1+2\lambda_a+0.1V_a)^{-1/4}.
\end{equation}
\end{lemma}
\begin{proof}
For a set of labels $S$, let $X=\sum_{a\in S}C_a^0$.
Its Laurent probability generating function has only negative
real nonzero roots. Indeed assign variable $z$ in the upper
half-plane to members of $S$ and $1+\mathrm i\epsilon$ to the
others. Use the sum of the resulting weighted variables times
$-\mathrm i$ for a row vacancy and the sum of weighted reciprocals
times $\mathrm i$ for a column vacancy. These weights have positive
real parts. At vertices with no choices use $\epsilon$. The deletion
ratio of the matching sum has positive real part by induction, being
the vacancy weight plus a nonnegative combination of reciprocals of
earlier ratios. As $\epsilon$ goes to zero the phase is constant
since the difference of vacancy counts is fixed. Local uniform
convergence and nonzero total mass exclude upper half-plane zeros.
Real coefficients and positivity give the assertion. In particular
$X$ has the law of an integer shift plus independent Bernoulli
variables, with variance contribution $p(1-p)$ for each parameter $p$.

Superpose two independent records. Their singly used internal
edges form alternating paths and cycles. Include a path of length
zero at a vertex vacant in both. For each path with distinct endpoint
labels put an edge between those labels. Swapping colours on a path,
including its endpoint choices, preserves the product weight and
transfers one unit of imbalance between its labels. This follows
from the shore parity of the path. Within each orbit of these swaps
the choices are independent fair bits. Write $K_S$ for the number
of edges crossing $S$ and $D_a$ for the degree at label $a$ in this
random multigraph. Computing the characteristic function of the
difference of the two copies of $X$, with $v=\cos\theta$, yields
\[
  \E v^{K_S}=\prod_p(1-\beta_p+\beta_p v),
                    \qquad \beta_p=2p(1-p).
\]
This is a polynomial identity. Thus $\E K_S=2\Var X$ and
$\E D_a=2V_a$. Also $\operatorname{Cov}(C^0)$ is half the expected
graph Laplacian by taking all indicator quadratic forms.

For $w_a\ge0$ put each label into $S$ independently with probability
$(1-e^{-w_a})/2$. The crossing probability of $ab$ is
$(1-e^{-w_a-w_b})/2$. Therefore
$2\E_S K_S\le\sum_a w_aD_a$ for a fixed graph. Weighted H\"older
and the generating function give
\begin{equation}\label{laplace}
 \log\E e^{-\sum_a w_aD_a}
 \le\E_S\log\E e^{-2K_S}
 \le-2\kappa\sum_a(1-e^{-w_a})V_a,\quad \kappa=(1-e^{-2})/4 ,
\end{equation}
since the crossing probability is at least
$((1-e^{-w_a})+(1-e^{-w_b}))/4$.

Condition on a swap orbit and use Fourier inversion on the first
record including its independent Poisson counts. At angle difference
$\theta$ each fair bit contributes in absolute value at most
$\exp(-(1-\cos\theta)/4)$, and each Poisson variable the same
expression with its mean replacing $1/4$. Integrate angles in any
order. If $d$ is the total coefficient joining the present angle
to those still to be integrated, H\"older with exponents given by
the reciprocal coefficient fractions bounds that integral by
\[
 \int_{-\pi}^{\pi}e^{-d(1-\cos\theta)}\frac{d\theta}{2\pi}
 \le\int_{-\pi}^{\pi}\frac{1}{1+d(1-\cos\theta)}\frac{d\theta}{2\pi}
 =(1+2d)^{-1/2}.
\]
This includes $d=0$. Take the geometric mean of the bounds in
forward and reverse order and use $(1+a)(1+b)\ge1+a+b$. The
conditional atom is at most $\prod_a(1+2\lambda_a+D_a/2)^{-1/4}$.
By the Gamma integral for negative powers and \eqref{laplace},
its expectation is bounded by the same expression averaged over
independent Poisson variables of means $2\kappa V_a$ in place of
$D_a$. For $A'\ge1$ and $N\sim\operatorname{Pois}(v)$,
\[
 \E(A'+N/2)^{-1}
 =\frac1{A'}\int_0^\infty e^{-t-v(1-e^{-t/(2A')})}\,dt
 \le\frac1{A'}\int_0^1 e^{-vu/(2A')}\,du
 \le (A'+v/4)^{-1}.
\]
The inequalities use $1-e^{-t/(2A')}\ge(1-e^{-t})/(2A')$
and $(1+y/2)(1-e^{-y})\le y$ for $y\ge0$.
Concavity of the fourth root and $\kappa/2>0.1$ prove \eqref{prob}.
\end{proof}

\subsection{A lower bound for the variances}
The imbalance depends on a choice only through its label. Thus we
may aggregate the choice weights here, setting
$u_{ia}=\sum_{c:\,a(i,c)=a}\omega_{ic}$ and $\mathbf U=(u_{ia})$.
Put
\[
 D_a^0=\sum_i u_{ia},\quad
 L_0=\operatorname{diag}(D^0)-\mathbf U^\mathsf T(I-Y)^+\mathbf U,\quad
 \ell_a=(L_0)_{aa}.
\]
Here the inverse acts on components reaching a label, with zero
on the remaining components. On the former the spectral radius
of $Y$ is less than one, by propagating a maximum until a deficient
row is reached. The inverse there is the nonnegative geometric
series. The quadratic form of $L_0$ minimizes the sum of weighted
squared potential differences over internal vertex potentials with
the label potentials fixed. In particular it is positive semidefinite,
with zero row sums and nonpositive off-diagonals.

\begin{lemma}\label{circuit}
With the notation above,
\[
       \sum_a(\ell_a-5V_a)_+
             \le16\{h_0-\T(Y)+O(\mu r^{-40})\}.
\]
\end{lemma}
\begin{proof}
For any internal marginal matrix $P$ bounded by $2b$ entrywise,
\begin{equation}\label{shortlower}
               \F(P)\ge\T(P)-O(\mu r^{-40}).
\end{equation}
Indeed on $tP$ up to $1-r^{-100}$, the row sums of $K$ are at
most $r^{100}$, so $\max(tPK)_{ij}\le\eta=2br^{100}$, as is the
row parameter in Lemma~\ref{transport}. By \eqref{upperK} all
off-diagonal $K_{ij}$ are at most $2\eta$. Iterate the lower
inequality $L$ times and retain only the short terms, using
$\log(1+K_{ij})\ge(1-2\eta)K_{ij}$ on edges. Each positive even
trace is at most $4n\mu b$, so endpoint and multiplier errors
are $O(n\mu b L(r^{-100}+\sqrt\eta))=O(\mu r^{-40})$.
The remaining derivative is nonnegative.

Fix label potentials $\one_S$, extend harmonically to internal
vertices, and put potential zero on components without a label.
Values lie in $[0,1]$. Orient internal edges from rows to columns,
and choice edges from rows to labels or labels to columns.
Let $b_e$ be the terminal minus initial potential and let $c_e$
be the difference with all internal potentials set to zero. Write
$w_e$ for the reference weights, including choices. Harmonicity gives
\[
   J_S=\one_S^\mathsf T L_0\one_S=\sum_e w_e b_e^2
                              =\sum_e w_e b_e c_e .
\]
The two arrays $w_e(1\pm b_e/2)$ sum to one at every internal
vertex and are feasible marginals. Test the variational formula
for the two tilts $\pm X$ of the records, where $X=\sum_{a\in S} C_a^0$,
with the corresponding arrays. Within a label split the perturbed
weight in the original proportions, which preserves the divergence.
The tilt contributions sum to $J_S$
and the divergences sum to at most $J_S/2$ by
$(1+y)\log(1+y)-y\le y^2$ for $y\ge-1$. By \eqref{shortlower}
the two internal entropy corrections sum to at least
$2\T(Y)-O(\mu r^{-40})$. Here we used convexity of the trace
of every even power of a symmetric matrix, by Jensen in an
eigenbasis of the midpoint. Hence
\[
 J_S/2\le 2(h_0-\T(Y)+O(\mu r^{-40}))
              +\log\E e^X+\log\E e^{-X}.
\]
The last two terms sum to at most $2(\cosh 1-1)\Var X$ by the
Bernoulli representation. Select each label with $\ell_a>5V_a$
independently with probability $1/2$ and no others.
The expected $J_S$ is at least a quarter of the sum of their
$\ell_a$ by the Laplacian form. Expected variance is at most half
the sum of their $V_a$ by the nonpositive covariances. Since
$8(\cosh1-1)<5$, the result follows.
\end{proof}

\begin{proposition}\label{labels}
Suppose the rectangle contains no admissible partial sheet and
has excess counts bounded as in Proposition~\ref{rectangle}.
Suppose also that $u_{ia}\le1-\tau$, $\tau=r^{-150}$, and
$\lambda_a+D_a^0\le r^{262}$. Put
\[
 U_a=\sum_i u_{ia}(1-u_{ia}),\qquad
 J_*=\sum_a\log(1+\lambda_a+U_a).
\]
Let $\B$ be the event of any prescribed vector of imbalances. Then
\begin{equation}\label{balance}
       \log\nu(\B)\le h_0+1.2(\mu+bH)x-0.002J_*.
\end{equation}
\end{proposition}
\begin{proof}
If $\Prb(\B)=0$ the bound holds with $\log 0=-\infty$. Otherwise
$\log\nu(\B)=h_0+\log\Prb(\B)$, so Lemma~\ref{concentration} gives
\[
 \log\nu(\B)\le h_0-\frac14\sum_a\log(1+2\lambda_a+0.1V_a).
\]
Replacing $0.1V_a$ by $0.02\ell_a$ costs at most
$0.005\sum_a(\ell_a-5V_a)_+$. By Lemma~\ref{circuit} and
\eqref{rectangleb} this is at most $0.05\mu x$ for large $n$,
since $\Psi\le\frac12\log(4/\gamma)\le x/2$.

On components reaching labels expand the inverse through its linear
term and put $R=\mathbf U^\mathsf T Y^2(I-Y)^+\mathbf U$. In semidefinite order,
\[
 0\preceq R\preceq
 \operatorname{diag}(D^0)-\mathbf U^\mathsf T(I+Y)\mathbf U
                   \preceq2\operatorname{diag}((U_a)_a).
\]
The middle difference is $L_0$. The middle matrix has nonpositive
off-diagonals, diagonal at most $U_a$, and row sums
$\mathbf U^\mathsf T Y^2\one\ge0$. The part of $R$ coming from eigenvalues
of $Y$ greater than $1-n^{-1/2}$ has rank at most $2(\mu+bH)$.
Indeed take $j=\lceil n^{1/4}\rceil$. By walk projection,
\[
 \tfrac12\tr Y^{2j}
   \le\mu(1+n(1-\delta)^j)+bH,\qquad
                   \delta=1-\sigma_2(A)^2 .
\]
Eigenvalues come in opposite pairs and each such positive
eigenvalue contributes $1-o(1)$ after pairing.
For the diagonal $s_a$ of this part of $R$, normalization by
$1/\sqrt{U_a}$ on both sides and the rank bound give
$\sum_{U_a>0}s_a/U_a\le4(\mu+bH)$.
The remaining diagonal loss, including $\mathbf U^\mathsf T Y \mathbf U$, is at most
$(1+\sqrt n)b(D_a^0)^2\le U_a/4$ since $U_a\ge\tau D_a^0$.
For the quadratic term this uses $\|Y \mathbf U_{\cdot a}\|^2\le b(D_a^0)^2$.
Thus $\ell_a\ge U_a/2$ except at most $16(\mu+bH)$ labels.
A zero $U_a$ also has $D_a^0=0$. Use
$\log(1+0.01v)\ge0.01\log(1+v)$ on the retained labels.
Even dropping a full quarter of $\log(1+\lambda_a+U_a)\le0.27x$
per exception costs at most $1.08(\mu+bH)x$. This proves \eqref{balance}.
\end{proof}

\section{Removing and reassembling partial sheets}\label{sec:assembly}

\subsection{Decomposition}
While an admissible partial sheet remains, select one. Remove from
this candidate all vertices of internal weight below $1-\tau/2$.
At most $2r^{110}/\tau$ are lost, and the loss at any other vertex
is at most $2br^{110}/\tau<\tau/2$. Then add outside vertices of
weight into the candidate greater than $1-\tau$ one at a time until
none remains. Two copies of one base vertex cannot both occur,
since the total weight from all those copies into the selected
opposite vertices is at most one. No vertex of a previously extracted
piece can be added, by its internal weight. Extract the result
as one piece. The procedure terminates and leaves a rectangle
$Y$ to which Proposition~\ref{rectangle} applies.

Write $k$ for the number of pieces. For piece $a$, write $h_a'$
for the number of missing base vertices and $L_a$ for the sum of
$A_{ij}$ over present pairs whose selected copies fail to be joined.
Initially $L_a\le r^{110}$. Deletions cannot increase it, and each
addition costs at most $\tau$. Thus
\[
   h_a'\le r^{261},\qquad L_a\le r^{111},\qquad
   H=\sum_a h_a',\qquad \mu=M-k+H/(2n).
\]
The copy count bound of Proposition~\ref{rectangle} holds with
this $H$, since the remaining count at a vertex is $M-k$ plus the
number of pieces missing it.

Each external edge from a remaining vertex $i$ to piece $a$ is
a choice labelled $a$. Their weight sum is $u_{ia}\le1-\tau$.
For every edge between different pieces use a Poisson variable
of mean its weight, directed from its column piece to its row piece
in Section~\ref{sec:balance}. Thus a rectangle row choosing $a$
adds one at $a$, whereas a row of $a$ going to a different piece
subtracts one at $a$. For a genuine matching $C_a$ counts externally
used columns of $a$ minus externally used rows of $a$.

Let $d_v$ be the outside weight from a vertex $v$ of piece $a$,
and $z_v$ the part going to base vertices present in $a$.
With $D_a=\lambda_a+D_a^0$ and $\beta_a$ the base weight between
missing rows and missing columns, we have
\begin{align}
 D_a&=\sum_{v\in a}d_v=h_a'-2\beta_a+2L_a,\quad
 \beta_a\le b(h_a')^2,\quad 0\le z_v\le d_v\le\tau,\label{counts}\\
 2L_a&=\sum_{v\in a}z_v\le\lambda_a+U_a/(1-\tau).
\end{align}
For the second inequality a remaining copy whose base vertex is
already present sends at most $\tau$ into $a$. In particular, writing
$Q_a=\min(1,\lambda_a+U_a)$, $Q=\sum_a Q_a$, we have
\begin{equation}\label{bounds}
     h_a'\le2D_a,\quad D_a\le r^{262} Q_a,\quad Q\log2\le J_*.
\end{equation}
Indeed $Q_a\ge\min(1,\tau D_a)$ and $D_a\le r^{262}$.

\subsection{Completing a piece}
Let $P_0=\per A$. From \eqref{predict} with reference scale one
and entry bound $b$,
\begin{equation}\label{crude}
      0\le\Lambda\le 10 r^2 x .
\end{equation}
The lower bound follows from $\Lambda\ge\F(A)\ge0$.
For a genuine choice of external edges at piece $a$, let $I_a$
be the set of endpoints used there, $k_a=|I_a|$, and $P_a$ the
weight of internal completions. Unequal numbers of remaining
rows and columns give zero. Set $k_0=r^{320}$.

\begin{lemma}\label{minor}
With $\log0=-\infty$,
\begin{equation}\label{inside}
 \log(P_a/P_0)\le \frac{h_a'-D_a}{2}+r^{-30}Q_a+
     \sum_{v\in I_a}(z_v+r^{-600})+3k_a\one_{\{k_a>k_0\}}.
\end{equation}
\end{lemma}
\begin{proof}
We detail the local comparison. Let $A'\le A$ have weight removed
at most $\tau'\le\tau$ in each row and column. Delete $s'$ rows
and $s'-1$ columns, $1\le s'\le2r^{320}$. In a positive matching
$F$ saturating remaining rows let $p$ be the unused column. To
leave another column $q$ unused take a simple column path
$p=p_0,\ldots,p_j=q$ avoiding deleted columns, where
$j=\lceil 10rx\rceil\le r^{3/2}$. Move row $F^{-1}(p_i)$
to $p_{i-1}$ for $1\le i\le j$. Give the path the product of the
new weights. Reversal preserves the product of matching and path
weights.

For every such $F$, total path weight is $(1\pm\eps)/n$ where
\begin{equation}\label{minorerror}
 \eps=n^{-3}+j r^2\tau'+r^4(j s'+(j+1)^2)/n .
\end{equation}
To see this, extend $F$ arbitrarily to a permutation $\widehat F$.
The transition $(P_{\rm c})_{uv}=A_{\widehat F^{-1}(v),u}$ is doubly
stochastic with the base singular values. Isolating the endpoints
bounds the deviation of $(P_{\rm c}^j)_{pq}$ from $1/n$ by
$b\sigma_2^{j-2}\le n^{-4}$. Replacing $A$ by $A'$ costs at most
$b\tau'$ at each step, using a remaining step to bound final
arrival by $b$, or the incoming distribution and a column sum
at the last step. For a deleted column at an interior time the mass
is at most $b^2$ by the two subpaths. For a repeated pair of times,
the return costs $b$ and the remaining transition from $p$ to $q$
costs at most $b$. The pair of endpoints cannot coincide.
Removing these paths proves \eqref{minorerror}. Every surviving
step arrives at a matched column, independently of the extension.

The matrix $A'$ has a positive perfect matching. Otherwise by Hall's
theorem, on one shore $k'\le(n+1)/2$ vertices have $l'<k'$ neighbours
(use an inclusion-minimal deficient set first, so its deficiency
is one, then the opposite complement if necessary). Applying the singular
bound to centered indicators gives
\[
 k'(1-\tau')\le k'l'/n+
 \sigma_2\sqrt{k'(1-k'/n)l'(1-l'/n)}.
\]
Since $l'(1-l'/n)\le k'(1-k'/n)$ this contradicts
$\tau<(1-\sigma_2)(n-1)/(2n)$.
Now delete one row at a time. At least one unused column is possible,
so reversal makes all possible, and the ratios between their weights
lie between $(1-\eps)/(1+\eps)$ and its reciprocal. Expanding in
the deleted row, whose remaining mass lies in
$[1-\tau'-s'b,1]$, bounds each log ratio for removing a row and a
column by $10(\eps+\tau'+s'b)$ in absolute value. This also
inductively verifies positivity of all minors used here. In particular for the ratio $R_{s'}$ of any such minor to the
preceding minor, and for sufficiently large $n$,
\begin{equation}\label{minorsteps}
 |\log R_{s'}|\le
 \begin{cases}
 n^{-0.99}& \tau'=0,\quad s'\le 2,\\
 r^{-670}& \tau'=0,\quad s'\le 2r^{320},\\
 r^{-145}& 0\le\tau'\le\tau,\quad s'\le 2r^{320}.
 \end{cases}
\end{equation}
For the first line, \eqref{minorerror} contributes $O(r^7/n)$.
The bounds concern one deletion of a row-column pair at a time.

If $k_a\le k_0$, first remove $s'=(h_a'+k_a)/2$ rows and as many
columns from the original matrix. Then lower the remaining
inconsistent entries linearly to zero. These removals cost at most
$\tau$ per line. The derivative of log permanent in any such entry
is a ratio of consecutive minors, within $2r^{-145}$ of one.
The remaining inconsistent mass is at least
$L_a-\sum_{v\in I_a}z_v$. Consequently
\[
 \log(P_a/P_0)\le -L_a+\sum_{v\in I_a}z_v+
                         s'r^{-670}+2r^{-145}L_a .
\]
Use $-L_a=(h_a'-D_a)/2-\beta_a$, \eqref{bounds}, and
$L_a\le r^{111}$ when $Q_a=1$, $L_a\le Q_a$ otherwise.
For $k_a>k_0$, \eqref{predict} and \eqref{crude} give the bound
$(h_a'+k_a)/2+10r^2x$, sufficient since $D_a+20r^2x\le k_0$.
\end{proof}

\subsection{A bound with marked positions}

For the coefficient proof we need a version of the scalar inequality
that permits some edge weights to be increased after parts of the
matching are exposed. Write $\mathcal R$ for a set of marked base
positions of total $A$-weight at most $2n^{-21/10}$. A piece is
\emph{good} if $D_a\le\tau$. Whenever $D_a\le1/2$ the piece has
one copy of each base vertex. Indeed, by \eqref{counts} and
$h'_a\le r^{261}$,
\[
 D_a\ge h'_a(1-2b h'_a)\ge \tfrac34 h'_a
\]
for large $n$, and $h'_a$ is an integer. Thus $h'_a=0$ even at $D_a=1/2$.

For the count of pieces we only need $u_{ia}\le D_a^0\le D_a$.
If $D_a\le1/2$, then $U_a=\sum_i u_{ia}(1-u_{ia})\ge(1-D_a)D_a^0$ and hence
$Q_a=\min(1,\lambda_a+U_a)\ge D_a/2$. In particular $D_a\le2Q_a$
on good pieces. If $D_a>1/2$, then $u_{ia}\le1-\tau$ gives
$Q_a\ge\min(1,\tau D_a)\ge\tau/2$. Thus every piece that is not
good contributes at least $\tau/2$ to $Q$, and there are at most
$2r^{150}Q$ such pieces.

For a perfect matching $F$ of the lift retain every good piece with
$k_a=0$. Write $S(F)$ for the number of marked edges used outside
the interiors of the retained pieces, $K(F)=\sum_{a\text{ good}} k_a$, and
$w(F)$ for the weight of $F$.

\begin{proposition}\label{marked}
For $A$ satisfying \eqref{wider}, the preceding decomposition satisfies
\begin{align}
 \log\sum_F\frac{w(F)}{P_0^M}\exp\{2S(F)+K(F)/n^{1/10}\}
     &\le -0.001\mu x-8\cdot10^{-7}J_*,\label{budget}\\
 \J(W)&\le4J_*+2\mu x .\label{renaming}
\end{align}
\end{proposition}

\begin{proof}
Set $\alpha_0=n^{-21/10}$. At any piece that is not retained, multiply
each marked internal entry by $e^2$. This increases the upper bound
in \eqref{inside} by at most $C\alpha_0$.
To check this, suppose first that $k_a\le k_0$ and let
$s'=(h_a'+k_a)/2$ when a completion exists. From the remaining matrix
with inconsistent positions suppressed, deleting a further $j$ pairs
increases the permanent by a factor at most $e^{Cj}$.
Up to $s'+j\le2k_0$ use \eqref{minorsteps} with the suppression
extended by zero change elsewhere. Beyond that point $j\ge k_0$.
Before the further deletions the permanent is at least
$P_0\exp(-s'r^{-670}-2r^{111})$ by the same log derivative argument
as in Lemma~\ref{minor}. Afterwards \eqref{predict} bounds it above
by $\exp(-(n-s'-j)+10r^2x)$. This proves the factor bound.
Expand the increment on marked entries. The total ratio is at most
$\sum_{j\ge0}(C\alpha_0)^j/j!$ by summing over the $j$ chosen
increments. For $k_a>k_0$ apply the last bound from \eqref{predict}
term by term in the same expansion and use the large-$k_a$ argument
of Lemma~\ref{minor}. A zero permanent stays zero. In total the
extra logarithmic cost is at most
\begin{equation}\label{piececharge}
          C\alpha_0(2r^{150}Q+K).
\end{equation}

\smallskip\noindent
\emph{The endpoint weights.}
Use the measure $\nu$ of Section~\ref{sec:balance}. Index external
choices and Poisson edges by $i$ with weight $\omega_i$ and count
$N_i$. Keep choices with the same label separate here, since their
endpoints and bonuses may differ. In a general record
$k_a$ counts all incident choices with multiplicity. Write $g_i$
for the sum of $z_v+r^{-600}$ over its endpoints in pieces, and put
\[
       G_*=\sum_i g_i N_i+3\sum_a k_a\one_{\{k_a>k_0\}} .
\]
Then $g_i\le3\tau$ and
\[
 \sum_i\omega_i g_i
 =\sum_a\sum_{v\in a}d_v(z_v+r^{-600})
 \le\sum_a(2\tau L_a+r^{-600}D_a)\le r^{-38}Q .
\]
We claim
\begin{equation}\label{moment}
     \log\nu(e^{4G_*})\le\mu(\Lambda-0.0019x)+r^{-25}Q .
\end{equation}
Exclude $D_a=0$ and set $\theta_a=\max(1,D_a^{-1/4})$.
For $k_0\ge4$,
\[
 \exp\left(12\sum_a k_a\one_{\{k_a>k_0\}}\right)
 \le\prod_a\big(1+e^{-k_0}\theta_a^{-4}(e^{13}\theta_a)^{k_a}\big).
\]
Expand using subsets $S$ of the pieces. Each choice receives
$e^{4g_i}$ and $e^{13}\theta_a$ per incident piece in $S$. Apply
\eqref{rectanglec} to the rectangle and use the exponential
moment formula for independent Poisson counts. Choices avoiding
$S$ cost at most $100\sum\omega_i g_i$ in the logarithm.
Those meeting $S$ cost at most $10^{16}\sum_{a\in S}D_a\theta_a^2$.
Indeed the rectangle uses a squared multiplier at just one
endpoint, and a Poisson edge uses the first power at each selected
endpoint, with $\theta_a\theta_{a'}\le(\theta_a^2+\theta_{a'}^2)/2$.
This cost is at most $k_0|S|/2$. Summing the expansion adds at most
$e^{-k_0/2}\sum_a\min(1,D_a)\le e^{-k_0/2}r^{262}Q$ in the logarithm.
Since $H\le2r^{262}Q$, the term $bHx$ is also absorbed in
\eqref{moment}.

\smallskip\noindent
\emph{Marked edges outside the pieces.}
Write $N$ for the Poisson count of marked edges between two distinct
good pieces. Let $N_{\rm out}$ count all other marked edges outside piece
interiors, including those internal to the rectangle. Put
\[
 E_0=\mu(\Lambda-0.0019x),\quad Z_*=\mu x+J_*,
 \qquad V=N_{\rm out}+K/n^{1/10} .
\]
For general records $K$ includes multiplicities. We have
\begin{equation}\label{outsidebonus}
             \log\nu(e^{8V})\le E_0+o(Z_*).
\end{equation}
Indeed, each edge counted by $N_{\rm out}$ touches a vertex of the rectangle
or a piece that is not good. Their total reference weight is at most
$Cn\alpha_0(\mu+2r^{150}Q)$. The cost for $K/n^{1/10}$ is
$O(n^{-1/10}Q)$, since it counts endpoints only on good pieces,
where $\sum_{a\text{ good}}D_a\le2Q$. These bounds follow by \eqref{rectanglec},
including its internal bonuses, and the Poisson exponential moment
formula. Both costs and $bHx$ are $o(Z_*)$.

For the remaining marked edges let $\B$ prescribe at each piece
the number of its columns minus the number of its rows. We claim
\begin{equation}\label{poissonbonus}
            \log\nu(\one_{\B} e^{8N})\le E_0+o(Z_*).
\end{equation}
Fix everything except the Poisson counts entering $N$. Let
$\mathcal S$ be the set of good pieces touched by a fixed external
edge in use, and $K'$ the contribution to $K$ from the fixed data.
Then $|\mathcal S|\le K'$. On $\B$, the remaining directed multigraph
is balanced outside $\mathcal S$, since each good piece has equally
many rows and columns. Pair arrivals with departures outside
$\mathcal S$. This partitions the edges into walks of positive length
with both ends in $\mathcal S$ and closed walks of length at least two.

Give every such edge weight $e^8$ times its mean. Drop the negative
Poisson exponent and the factorial denominators. Outgoing weight
at each piece is at most $\zeta=2e^8\alpha_0$, and total weight
is $O(J_*)$ by $D_a\le2Q_a$ on good pieces. Thus all candidate
walks from $\mathcal S$ have weight sum at most $|\mathcal S|\zeta/(1-\zeta)$.
Rooted closed walks cost $O(J_*\zeta/(1-\zeta))$ by summing the
first edge separately. Retain edge identities. A multiset of walks
recovers the multiplicity vector, so allowing arbitrary multisets
gives an upper bound. Each walk weight is at most $1/2$.
The geometric series for each walk give a combined bound
$\exp(C\alpha_0(K'+J_*))$. Now restore the independent Poisson
law, use $K'\le K$ and $C\alpha_0\le n^{-1/10}$, and apply
\eqref{outsidebonus}. This proves \eqref{poissonbonus}.

\smallskip\noindent
\emph{Normalization and balance.}
Let $w$ be the total weight between distinct pieces and set
$y_0=\sum_e Y_e$. Counting incident mass gives
\[
 \sum_a D_a=2w+2n\mu-2y_0,\qquad
              \sum_a(h_a'-D_a)/2=(k-M)n+y_0-w .
\]
Every perfect matching gives a record satisfying $\B$ with each
Poisson count zero or one. If the product of the weights outside
the piece interiors is $g$, the record has $\nu$-mass $e^{y_0-w}g$.
The factor $e^{y_0}$ comes from $\nu_0$ and $e^{-w}$ from the
Poisson law, with all factorials equal to one. Thus converting back
to $g$ and including the leading piece factors from \eqref{inside}
gives
\[
 P_0^{k-M}\exp\left(w-y_0+\frac12\sum_a(h'_a-D_a)\right)
 =e^{(k-M)\Lambda}
 =e^{-\mu\Lambda+H\Lambda/(2n)} .
\]
Use \eqref{inside} and \eqref{piececharge}, absorbing the term
$C\alpha_0K$ together with the requested $K/n^{1/10}$ into
$2K/n^{1/10}$. Permitting repeated endpoints
in the upper bound, we obtain for the left side of \eqref{budget}
the estimate
\begin{equation}\label{assembly}
 -\mu\Lambda+o(J_*)+\log\nu(\one_\B e^{G_*+2V+2N}).
\end{equation}
Here \eqref{bounds} and \eqref{crude} absorb the remaining errors.
The total mass is positive since a base perfect matching lifts.
With $\rho=1/2000$, H\"older bounds the integral by
\[
 \nu(\B)^\rho\,
 \nu(e^{4G_*})^{1/4}\,
 \nu(e^{8V})^{1/4}\,
 \nu(\one_\B e^{8N})^{1/4}\,
 \nu(1)^{1/4-\rho}.
\]
Apply \eqref{balance}, $h_0=\log\nu(1)\le\log\nu(e^{8V})$,
\eqref{moment}, \eqref{outsidebonus} and \eqref{poissonbonus}.
The result in \eqref{assembly} is at most
\[
 -(0.0019-1.2\rho)\mu x-0.002\rho J_*+o(Z_*)
                =-0.0013\mu x-10^{-6}J_*+o(Z_*).
\]
This proves \eqref{budget}.

\smallskip\noindent
\emph{Relabelling.}
Finally retain $\min(k,M)$ pieces and assign them to distinct sheets.
Release all vertices of any surplus pieces. Add to each retained
piece $a$ every rectangle vertex $i$ with $u_{ia}>1/2$.
No copy is claimed twice, and the total weight from a base fibre
to the old piece is at most one. Thus no label already represented
by a copy of internal weight at least $1-\tau$ can be duplicated.
Old vertices have unrecovered external weight at most
$\lambda_a+2U_a$. The added vertices have total shortfall at most
$2U_a$. Each still missing base vertex sends weight at least
$1-bh_a'\ge1/2$ from its entire fibre to the old piece. This weight
is included in the old unrecovered amount, so at most
$2(\lambda_a+2U_a)$ vertices are missing. Fill the unassigned
places independently at every base vertex. For the resulting
sheet, total outward weight from both shores is at most
$3\lambda_a+8U_a$. By double stochasticity this equals twice its
row outward weight $d_a$. Consequently
\[
    \J(W)\le4J_*+2\mu x ,
\]
using $\log(1+n)\le2x$ on the $(M-k)_+\le\mu$ remaining sheets.
This proves \eqref{renaming} and finishes the proposition.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm}]
Take the marked set empty and drop the nonnegative bonus in
\eqref{budget}. Apply \eqref{renaming}. The equality assertion
follows from the definition of $\J$ and the product on trivial lifts.
\end{proof}

\section{Matching the mean and controlling phases}\label{sec:phase}

From here through Section~\ref{sec:extract} assume the hypotheses
of Theorem~\ref{coeff}. Discard positions with $m_{ij}=0$. The set
$\mathcal R$ of \emph{rare} positions consists of the positive counts
below $T_0=n^{31/10}\log M$. Let $\mathcal H$ contain the remaining
positive positions. Write
\begin{equation}\label{raredata}
       R=\sum_{e\in\mathcal R}m_e=M\alpha,\qquad
       \alpha\le n^{-21/10},\qquad q=T_0/(2M).
\end{equation}
Here $e$ denotes a base position. Constants denoted by $C,c$ below
are positive and absolute unless specified otherwise. We recall
$r=2n^{1/1000}$ and $\tau=r^{-150}$.

The proof separates three scales. For the regular positions we use
Fourier inversion on at most $n^2$ coordinates. On the rare positions
we extract coefficients without a Gaussian approximation. Finally
we allow the lift to use some edges outside the full sheets.
Table~\ref{powers} records the margins in these estimates. It uses
$a_0=n^{2.08}\log M/M$ for the Fourier cutoff and $T=M n^{-41/20}$
for the number of exposed sheets. In the last two rows the exponent
is evaluated at $M=n^{17/4}$, since $M/\log M$ increases.

\begin{table}[ht]
\centering
\small
\caption{Quantities required to tend to zero, uniformly in the lift.}
\label{powers}
\vspace{0.45em}
\renewcommand{\arraystretch}{1.12}
\begin{tabular}{@{}lll@{}}
\toprule
Use & Quantity & Upper order\\
\midrule
Fourier tail & $n^2\log M/(M n^{-0.04}a_0)$ & $n^{-0.04}$\\
Width on the central region & $na_0/q$ & $n^{-0.02}$\\
Gaussian error & $n^{3.04}/(Mq)$ & $n^{-0.06}/\log M$\\
Rare positions & $n^{2.05}\alpha$ & $n^{-0.05}$\\
Reduction in sample size & $n^2(T+R)/M$ & $n^{-0.05}$\\
Pieces with $D_a>\tau$ & $r^{150}n^2\log M/T$ & $n^{-0.05}\log n$\\
Tail of $K$ & $n^2\log M/(T n^{-1/10})$ & $n^{-0.10}\log n$\\
\bottomrule
\end{tabular}
\end{table}

\begin{lemma}\label{tilt}
There is a doubly stochastic matrix $A$ satisfying \eqref{wider} with
\[
 (1-n^{-1/2})y\le A\le(1+n^{-1/2})y,\qquad \E_A F=y .
\]
Here $\Prb_A(F)=\prod_i A_{i,F(i)}/P_0$, $P_0=\per A$, and we identify
a permutation $F$ with its matrix. For a set of $s$ distinct positions
the probability of using them all is at most $C^s\prod_e y_e$,
with the product over that set.
\end{lemma}
\begin{proof}
Consider the compact convex set of doubly stochastic matrices in the
indicated entrywise interval. The difference from $y$ has operator
norm at most $n^{-1/2}$ by the absolute row and column sums. Thus
\eqref{wider} holds on this set. By \eqref{minorsteps}, at every
positive position $(\E_A F)_{ij}/A_{ij}=\exp(O(n^{-0.99}))$.
The permanent is positive by Hall's theorem. Consequently the continuous
map $A\mapsto y+A-\E_A F$ takes the set into itself. Brouwer's
fixed point theorem gives the required $A$.

Deleting any $s$ rows and $s$ columns leaves permanent at most
$e^{Cs}P_0$. Up to $2r^{320}$ use \eqref{minorsteps}. Beyond this
use \eqref{predict} and \eqref{crude}, which give the upper bound
$\exp(s+10r^2x)$ on the ratio. Multiplying by the specified weights
proves the probability bound. Incompatible positions have probability zero.
\end{proof}

Put $A^\circ=A\one_{\mathcal H}$ entrywise. Write $\Prb_H$ for the law
conditioned on avoiding all rare positions, an event of probability
at least $1-\alpha$. For $s=1,2$ compatible positions of $\mathcal H$,
\begin{equation}\label{pairmarg}
 \Prb_H(\text{all specified positions used})
      =(1+O(n^{-0.99}))\prod_e A^\circ_e .
\end{equation}
Indeed use \eqref{minorsteps} before conditioning and the last part
of Lemma~\ref{tilt} to sum over an additional rare position.

\subsection{Coordinates and two quadratic estimates}
There is a spanning tree in $\mathcal H$ with each entry at least
$n^{-1.01}$. Take a set $S$ of $1\le s\le n$ base vertices, let
$\widehat A$ be the symmetric adjacency matrix of the base, and
put $f=\one_S-(s/(2n))\one$. Counting each crossing edge once gives
\[
 \sum_{e\in\partial S} A_e=f^{\mathsf T}(I-\widehat A)f
 \ge (1-\sigma_2(A))s(1-s/(2n))\ge s/(4r).
\]
Here $1-\sigma_2(A)\ge1/(2r)$ by \eqref{wider}. By Lemma~\ref{tilt}
the rare edges in this cut have weight at most
$\sum_{e\in\mathcal R}A_e\le(1+n^{-1/2})\alpha\le2\alpha$.
Edges below $n^{-1.01}$ remove at most $sn^{-0.01}$ more.
Since $2\alpha+sn^{-0.01}<s/(4r)$ for large $n$, every nontrivial
cut has a surviving edge. Fix such a tree.
Let $d$ be the number of other edges of $\mathcal H$, called chords.
Once the rare counts and all margins are prescribed, the chord
counts determine the table by working inwards from the leaves.

Write $X(F)\in\{0,1\}^d$ for the chord indicators. Extend chord
angles $t$ by zero on the tree and on rare positions. Define
\[
 \begin{aligned}
 \phi(t)&=\E_H e^{\mathrm i t\cdot X},\qquad
 \Sigma=\operatorname{Cov}_H X,\qquad V(t)=t^\mathsf T\Sigma t,\\
 E(t)&=\min_{|u_i|=|v_j|=1}
       \sum_{ij\in\mathcal H} A^\circ_{ij}|e^{\mathrm i t_{ij}}-u_i v_j|^2,\\
 D(t)&=\min_{a_i,b_j\in\R}
       \sum_{ij\in\mathcal H} A^\circ_{ij}(t_{ij}-a_i-b_j)^2 .
 \end{aligned}
\]
The quadratic form $D$ is positive definite,
since a sum of row and column potentials vanishing on the tree
vanishes everywhere. A zero-dimensional integral is understood as one.

\begin{lemma}\label{flux}
For $t\in[-\pi,\pi]^d$ and, respectively, $t\in\R^d$,
\begin{equation}\label{phasedecay}
 1-|\phi(t)|^2\ge n^{-0.04}\frac{E(t)}{1+E(t)},
       \qquad V(t)\ge n^{-0.04} D(t).
\end{equation}
\end{lemma}

\begin{proof}
Fix $F$ from $\Prb_H$. Let $P_{\rm r}=A^\circ F^{\mathsf T}$,
$l=\lceil20r\log n\rceil$, $h=2l+1=o(n^{0.002})$.
All positive powers of $P_{\rm r}$ have entries at most $b$ and row and
column sums at most one. For $l\le j\le h$,
\begin{equation}\label{walkmix}
       |(P_{\rm r}^j)_{uv}-1/n|\le n^{-10}+2j\alpha .
\end{equation}
Indeed $AF^{\mathsf T}$ preserves constants and contracts their
orthogonal complement by $\sigma_2(A)$. Telescoping accounts for
the removed mass.

Choose minimizing phases in $E(t)$, with residual angles
$\eta_{ij}\in[-\pi,\pi]$ given by
$e^{\mathrm i\eta_{ij}}=e^{\mathrm i t_{ij}}/(u_i v_j)$.
Put $D_1=\sum A^\circ_{ij}\eta_{ij}^2\le(\pi/2)^2 E(t)$.
Give the step $i\to j$ angle
$\eta_{i,F(j)}-\eta_{j,F(j)}$. For a rooted closed walk $C$
let $p_C$ be the product of transition weights and $\theta_C$ the
sum of these angles. Write
\[
 L_j(F)=\sum_{|C|=j}p_C|1-e^{\mathrm i\theta_C}|^2 .
\]

\smallskip\noindent
\emph{A lower bound from the middle step.}
For each root, consider walks of length $h$ with middle step $i\to j$.
For every $i$ sample a prefix of length $l$ from the root to $i$
proportionally to its weight, and independently for every $j$ a
suffix from $j$ to the root. Use the same prefix across all $j$
and the same suffix across all $i$. For each realization the phases
of the concatenations equal $e^{\mathrm i t_{i,F(j)}}$ times unit
row and column factors. Both path normalizers are at least $1/(2n)$
by \eqref{walkmix}. Taking expectations, the contribution of each
root is at least $E(t)/(4n^2)$, so $L_h(F)\ge E(t)/(4n)$.

We can discard walks with repetitions at small cost. For $2\le j\le h$,
Cauchy--Schwarz on the angles, followed by fixing one step, gives
\[
 L_j(F)\le C j^2 b\left(D_1+\sum_i\eta_{i,F(i)}^2\right).
\]
Here the return to the fixed step has weight at most $b$ and the
column sums of $P_{\rm r}$ are at most one. Also $L_1=0$.
Cut a walk at a repeated vertex into two rooted closed walks. For
each cut location and length, summing the return weight of the
other walk costs at most $b$. By
$|1-uv|^2\le2(|1-u|^2+|1-v|^2)$ for unit phases, the contribution
of nonsimple walks is at most $4hb\sum_{j<h}L_j(F)$.
Its expectation is $O(h^4 b^2 D_1)=o(E(t)/n)$ by \eqref{pairmarg}.

\smallskip\noindent
\emph{Cancellation under cycle reversal.}
For simple rooted cycles of length $h$ set
\[
 Z(F)=\sum_C p_C(1-e^{\mathrm i\theta_C}),\qquad
 \psi(F)=e^{\mathrm i t\cdot X(F)} .
\]
Thus $\Re\E_H Z\ge E(t)/(10n)$. Move every row on $C$ to the
column of its successor. This gives a new matching $F'$ and the
reversed rooted cycle. The map is an involution preserving the
product of matching probability and cycle weight. Moreover
$\psi(F')/\psi(F)=e^{\mathrm i\theta_C}$, since row and column
phases cancel. Hence $\E_H(\psi Z)=0$, and
\begin{equation}\label{cyclecs}
 |\E_H Z|^2=|\E_H[(1-\overline{\phi}\psi)Z]|^2
             \le(1-|\phi|^2)\E_H|Z|^2 .
\end{equation}
We estimate the second moment before applying this inequality.

For a fixed first step $i\to j$, $i\ne j$, the weight of simple
returns of length $h-1$ is $(1+O(n^{-0.99}))/n$.
Indeed \eqref{walkmix} gives the unrestricted return. A repeated
pair of times costs at most $b^2$, one factor for the return loop
and one for the remaining path between distinct endpoints.
There are $O(h^2)$ pairs, and $nh^2 b^2=O(n^{-0.99})$.
For $i=j$ the angle is zero. Put
\[
 S=\sum_i\eta_{i,F(i)}-\sum_{ij} A^\circ_{ij}\eta_{ij},\qquad
 D_F=\sum_i\eta_{i,F(i)}^2.
\]
Expanding the exponential to first order, using cyclic symmetry
of the rooted sum and the simple return estimate, gives
\begin{equation}\label{cyclelin}
 \left|Z-\frac{\mathrm i h}{n}S\right|
 \le \frac{C h}{n}
 \left[n^{-0.99}\sqrt{n(D_1+D_F)}+h(D_1+D_F)\right].
\end{equation}
In the linear term the sum over first steps is
$\sum A^\circ_{ij}\eta_{ij}-\sum_j(\sum_i (P_{\rm r})_{ij})\eta_{j,F(j)}$.
The missing column sums are at most $2\alpha$.
For the quadratic remainder use $\theta_C^2\le h\sum_{\rm steps}
(\eta_{i,F(j)}-\eta_{j,F(j)})^2$ and the same return estimate.

By \eqref{pairmarg}, $\E_H D_F=O(D_1)$ and
$\E_H D_F^2=O(D_1+D_1^2)$, since $|\eta|\le\pi$. Also
$\E_H S^2=O(n^{0.01}D_1)$. Indeed, the diagonal terms cost $O(D_1)$.
Pairs sharing a row or column cost $O(D_1)$ by weighted Cauchy--Schwarz
on each line. The remaining errors in the centered expansion cost at most
$C n^{-0.99}(\sum A^\circ_{ij}|\eta_{ij}|)^2\le C n^{0.01}D_1$.
Thus \eqref{cyclelin} gives
$\E_H|Z|^2\le n^{-2+0.02}(D_1+D_1^2)$ for large $n$.
Using \eqref{cyclecs} proves the first bound of \eqref{phasedecay}.

As $t$ tends to zero along any fixed ray, $E(t)=(1+o(1))D(t)$.
Indeed $E\le D$, and the principal residuals tend to zero. Their
alternating sum along each fundamental cycle is congruent to the
chord angle, hence equal to it for small $t$. Thus $t-\eta$ is
a row plus column potential, and $D(t)\le (1+o(1))E(t)$.
Taking the quadratic part proves the second bound.
\end{proof}

\section{The central Fourier integral}\label{sec:gauss}

All Fourier integrals use $dt/(2\pi)^d$. Put
\[
 G=(2\pi M)^{-d/2}(\det\Sigma)^{-1/2},\quad
 a_0=n^{2.08}\log M/M,\quad
 \Omega=\{t\in\R^d:D(t)\le a_0\}.
\]
Since $\|\Sigma\|\le n$, $-\log G\le C n^2\log M$.
Every edge of $\mathcal H$ has $A^\circ_e\ge q$. The fundamental cycle
through any chord has length at most $2n$, so
$\|t\|_\infty\le\sqrt{2nD(t)/q}$. In particular $\Omega$ is inside
the Fourier cube since $na_0/q=2n^{-0.02}$.
Conversely if $E(t)\le c a_0$ in the cube, the alternating sum of
principal residuals on each fundamental cycle has absolute value
at most $(\pi/2)\sqrt{2nc a_0/q}<\pi$. As in Lemma~\ref{flux},
the sums equal the chord angles. Thus $D(t)\le(\pi/2)^2 E(t)$, so
for small absolute $c$ we have $t\in\Omega$.

Take $M-L_0$ independent copies of $\Prb_H$ with
$0\le L_0\le 2M n^{-41/20}+R$. On each copy $s$ one may further
condition on avoiding a set of positions $F_s$, where
\begin{equation}\label{forbid}
 f_s=\sum_{e\in F_s}y_e\le2\tau,\qquad
 W_0=\sum_s f_s\le C_0 n^2\log M
\end{equation}
for any fixed $C_0$. Let $\phi_s$ be the characteristic function
after this conditioning. Under $\Prb_H$ the chance of using a
forbidden position is at most $f_s/(1-\alpha)$, so
$|\phi_s-\phi|\le C f_s$. Outside $\Omega$ in the Fourier cube,
$E(t)>c a_0$ and \eqref{phasedecay} gives $|\phi(t)|\le e^{-\eta}$
for $\eta=c' n^{-0.04}a_0$ with a sufficiently small $c'>0$.
Since $\eta=o(1)$,
$|\phi_s(t)|\le e^{-\eta}+C f_s\le e^{-\eta+C' f_s}$.

Multiplying over $M-L_0=(1-o(1))M$ sheets and integrating gives
\begin{equation}\label{outerint}
 \int_{[-\pi,\pi]^d\setminus\Omega}
 \prod_{s=1}^{M-L_0}|\phi_s(t)|\,\frac{dt}{(2\pi)^d}
 \le\exp\{-cM n^{-0.04}a_0+C W_0\}=o(G),
\end{equation}
since $M n^{-0.04}a_0=n^{2.04}\log M$.
The Gaussian integral of $e^{-MV(t)/2}$ outside $\Omega$ in
$\R^d$ is also $o(G)$, by reserving half the exponent for integration.

\subsection{Gaussian control of the Taylor errors}

For any $t$ take a least-squares residual $u_e(t)=t_e-a_i-b_j$ on
$\mathcal H$ as in $D(t)$. It is linear in $t$. On matchings of
$\mathcal H$, subtracting the potentials changes $t\cdot X$ by a
constant. The centered value $Z_t=t\cdot(X-\E_H X)$ satisfies
\begin{equation}\label{centerwidth}
    |Z_t|\le w(t)=2\sqrt{nD(t)/q}.
\end{equation}
This bound follows by Cauchy--Schwarz on the $n$ chosen entries.
On $\Omega$, $w=O(n^{-0.01})$. Write
$\kappa_j(t)=\E_H Z_t^j$ for $j=3,4$. Then
\begin{equation}\label{taylor}
 \log\big(e^{-\mathrm i t\cdot\E_H X}\phi(t)\big)
          =-V(t)/2-\mathrm i\kappa_3(t)/6+O(\kappa_4(t)).
\end{equation}
With the extra conditioning at $s$ the log absolute value is at most
$-V(t)/2+C\kappa_4(t)+C f_s w(t)^2$. Indeed the variance changes
by $O(f_s w^2)$ and the fourth centered moment is at most a constant
times the original one by Jensen's inequality and the probability
of the conditioning event.

The following bounds keep the fourth moment inside the integral.
For a standard Gaussian vector $g$ write $t=\Sigma^{-1/2}g/\sqrt M$.
For any fixed $C>0$,
\begin{align}
 \E_g (M\kappa_3(t))^2&=o(1),\label{cubic}\\
 \E_g\one_\Omega(t)\exp\{C M\kappa_4(t)\}&\le1+o(1).\label{fourth}
\end{align}
To see this, put $\xi=\Sigma^{-1/2}(X-\E_H X)$.
By \eqref{phasedecay} and \eqref{centerwidth},
\begin{equation}\label{leverage}
 \E_H\xi\xi^{\mathsf T}=I,\qquad
 \|\xi\|^2\le B_0^2=4 n^{1.04}/q,\qquad d B_0^2/M=o(1).
\end{equation}
For independent copies $\xi,\xi'$ the six Gaussian factors pair to give
\[
 \E_g(M\kappa_3(t))^2=M^{-1}\E\big[
 9\|\xi\|^2\|\xi'\|^2\langle\xi,\xi'\rangle
       +6\langle\xi,\xi'\rangle^3\big]\le15 B_0^2 d/M .
\]
Indeed $\|\E(\|\xi\|^2\xi)\|^2\le\E\|\xi\|^4$ by testing against a
unit vector, and $\E\langle\xi,\xi'\rangle^2=d$.

For \eqref{fourth} use the rank-one geometric Brascamp--Lieb
inequality \cite[Proposition~2.8]{bcct}. In its Gaussian form,
if $\sum_j c_j v_j v_j^\mathsf T=I$ for unit vectors $v_j$ and
$c_j>0$, then for nonnegative functions $f_j$ and $Z\sim N(0,1)$,
\[
 \E_g\prod_j f_j(v_j^\mathsf T g)^{c_j}
                 \le\prod_j(\E f_j(Z))^{c_j}.
\]
The Gaussian densities insert exactly since $\sum c_j=d$ and the
quadratic forms sum to $\|g\|^2$.

Here is a direct proof for the functions we use. First truncate to
continuous functions bounded above and bounded below by one.
Replace $f_j(x)$ by
$h_j(s,x)=\E f_j(e^{-s}x+\sqrt{1-e^{-2s}}Z)$ in the product,
calling the new product $H_s(g)$. For $s>0$ differentiation of the
Gaussian kernel gives $\partial_s h_j=\partial_{xx}h_j-x\partial_x h_j$.
Writing $a_j=\partial_x\log h_j(s,v_j^\mathsf T g)$, Gaussian
integration by parts gives
\[
 \frac{d}{ds}\E H_s=\E\left[H_s\left(
          \sum_j c_j a_j^2-\left\|\sum_j c_j a_j v_j\right\|^2\right)\right]\ge0 .
\]
Indeed the matrix with columns $\sqrt{c_j}v_j$ has orthonormal rows.
For $s$ in compact subintervals of $(0,\infty)$ the first two spatial
derivatives of the smoothed functions are bounded. Take the limits
at zero and infinity by dominated convergence and then increase
the truncations by monotone convergence.

Use the nonzero values $\xi_j$ of
$\xi$ of probabilities $p_j$ and take
\[
 v_j=\xi_j/\|\xi_j\|,\quad c_j=p_j\|\xi_j\|^2,\qquad
 f_j(z)=\exp\{\min(C\|\xi_j\|^2 z^4/M,z^2/4)\}.
\]
On $\Omega$ the first term realizes the minimum by \eqref{centerwidth}.
Thus the left integrand agrees there with the exponential in
\eqref{fourth}. Since $e^u-1\le u e^u$ for $u\ge0$, each expectation
on the right is at most $1+C'\|\xi_j\|^2/M$.
Now \eqref{leverage} proves \eqref{fourth}.

\begin{lemma}\label{localupper}
In the setting of \eqref{forbid} the sum of the chord vectors has
every atom bounded by $G\exp(o(1)(1+W_0))$.
\end{lemma}
\begin{proof}
By Fourier inversion it suffices to integrate the absolute value.
Use \eqref{outerint} off $\Omega$. On $\Omega$, after division by
$G$, the bound from \eqref{taylor} costs at most $\exp(o(1)W_0)$
times
\[
 \E_g\one_\Omega(t)\exp\{L_0 V(t)/2+CM\kappa_4(t)\}.
\]
This is at most $1+o(1)$ by Cauchy--Schwarz, \eqref{fourth} and
$\E_g e^{L_0 V(t)}=(1-2L_0/M)^{-d/2}=1+o(1)$ since $dL_0/M=o(1)$.
\end{proof}

\subsection{Extending the potentials to rare positions}

Extend $u$ to $\mathcal R$ by $u_{ij}=-a_i-b_j$.
For each rare edge, the tree path between its endpoints gives
$u_{ij}$ as an alternating sum of residuals, up to sign. The choice
of tree implies
\begin{equation}\label{rarepath}
                 |u_{ij}|^2\le 2n^{2.01}D(t).
\end{equation}
For a matching under the full law $\Prb_A$ let $N_{\mathcal R}$ count the rare
positions used, and put
\[
 u(F)=\sum_{e\in F}u_e,\qquad
 B_R(t)=\E_A[(N_{\mathcal R}+\alpha)u(F)^2],\qquad
 \chi(t)=\E_A e^{\mathrm i t\cdot X}.
\]
In particular $u(F)$ differs from $t\cdot X$ by a constant, including
on matchings that use rare edges.

\begin{lemma}\label{raretrace}
For every fixed $C>0$ and $t=\Sigma^{-1/2}g/\sqrt M$,
\begin{equation}\label{smallexp}
          \E_g\exp(CM B_R(t))=1+o(1).
\end{equation}
On $\Omega$ we have $|\chi(t)|\ge1/2$ and
\begin{align}
 \log(\chi(t)e^{-\mathrm i t\cdot\E_A X})
  &=-V(t)/2-\mathrm i\kappa_3(t)/6+O(\kappa_4(t)+B_R(t)),\label{rarephase}\\
 \sum_{e\in\mathcal R}\frac{|\lambda_e(t)-m_e|^2}{m_e}
  &\le C M B_R(t),\qquad
 \lambda_e(t)=M\frac{\E_A[\one_{\{e\in F\}} e^{\mathrm i t\cdot X}]}{\chi(t)}.
 \label{raremean}
\end{align}
\end{lemma}
\begin{proof}
For a fixed matching use the dual norm of $D$ on linear forms in
$t$. The squared norm of the sum of the regular residuals in $F$
is at most $\sum_{e\in F\cap\mathcal H}1/A^\circ_e$ by Cauchy--Schwarz.
For the remaining sum it is at most $2 n^{2.01}N_{\mathcal R}^2$ by
\eqref{rarepath}. Since $V\ge n^{-0.04}D$, this gives
\[
 \E_g M B_R(t)\le C n^{0.04}\E_A\left[
 (N_{\mathcal R}+\alpha)\left(\sum_{e\in F\cap\mathcal H}1/A^\circ_e+n^{2.01}N_{\mathcal R}^2\right)\right]
      \le C n^{2.05}\alpha=o(1).
\]
Indeed $\E_A N_{\mathcal R}^j=O(\alpha)$ for $1\le j\le3$, and
$\E_A[(N_{\mathcal R}+\alpha)\one_{\{e\in F\}}]\le C\alpha A^\circ_e$ for regular
edges, by Lemma~\ref{tilt}. The nonnegative quadratic form
$M B_R(t)$ in $g$ has trace $o(1)$. Multiplying
$(1-2C\lambda)^{-1/2}$ over its eigenvalues proves \eqref{smallexp}.

On $\Omega$, $\E_A u(F)^2\le C(n+n^{2.01}\alpha)D(t)=o(1)$, by
Cauchy--Schwarz on regular entries and \eqref{rarepath} on the
others. Hence $|\chi|\ge 1/2$. For the difference between the
two laws, let $\Delta$ denote expectation under $\Prb_A$ minus
expectation under $\Prb_H$. Conditioning on $N_{\mathcal R}=0$ gives
\[
  |\Delta u(F)|^2\le C\alpha B_R(t),\qquad
  |\Delta(e^{\mathrm i u(F)}-1-\mathrm i u(F))|\le C B_R(t).
\]
Put $\|u\|_{2,A}=(\E_A u(F)^2)^{1/2}=o(1)$ and write
$z_A=\E_A e^{\mathrm i u(F)}$, $z_H=\E_H e^{\mathrm i u(F)}$.
Since $\Prb_A(N_{\mathcal R}=0)\ge1-\alpha$, both $z_A$ and $z_H$
are within $O(\|u\|_{2,A})$ of one. Integrating the derivative of
the logarithm along the segment joining them gives
$\log z_A-\log z_H=(z_A-z_H)(1+O(\|u\|_{2,A}))$. The error from
the linear term is at most
\[
 C|\Delta u(F)|\,\|u\|_{2,A}
 \le C\sqrt{B_R(t)}\,\sqrt{\alpha}\,\|u\|_{2,A}
 \le C B_R(t).
\]
Thus $\log z_A-\log z_H=\mathrm i\Delta u(F)+O(B_R(t))$.
Subtracting the means and using \eqref{taylor} proves \eqref{rarephase}.
Finally, subtract $\chi$ inside the numerator defining
$\lambda_e-m_e$ and apply Cauchy--Schwarz on $\{e\in F\}$.
The sum in \eqref{raremean} is at most
$CM\E_A[N_{\mathcal R} |e^{\mathrm i u(F)}-\E_A e^{\mathrm i u(F)}|^2]\le CM B_R(t)$
since $\E_A N_{\mathcal R}=\alpha$.
\end{proof}

\section{Extracting the rare counts}\label{sec:rare}

Let
\[
        \Pi=\prod_{e\in\mathcal R}e^{-m_e}m_e^{m_e}/m_e!,
        \qquad p_*=G\Pi .
\]
A single sheet uses a rare position with probability at most $\alpha$,
but $R^2/M$ may be large. We keep simultaneous uses on the same
sheet. The following calculation expands around $z_e=1$, so that
the errors start in degree two after matching the linear terms.

\subsection{A coefficient bound for products}

\begin{lemma}\label{poisson}
Let $p_e=m_e/M$ on $\mathcal R$. Take at most $M$ multi-affine
polynomials $f_s(1+u)$ in the rare variables with constant term one.
Suppose for each nonempty subset $J$ the corresponding coefficient
has modulus at most $C^{|J|}\prod_{e\in J}p_e$, for fixed $C$.
Write $\lambda_e=\sum_s\partial_e f_s(1)$ and $f=\prod_s f_s$.
\begin{enumerate}
\item For real $\lambda_e\ge0$ and integers $0\le s_e\le m_e$,
\begin{equation}\label{rareupper}
        |[z^{m_{\mathcal R}-s}]f(z)|
              \le (1+o(1))\Pi\exp(2\textstyle\sum_e s_e).
\end{equation}
\item For complex $\lambda_e$ let $D_\lambda=\sum_e|\lambda_e-m_e|^2/m_e$.
Then
\begin{equation}\label{rareexact}
 \frac{[z^{m_{\mathcal R}}]f(z)}{\Pi}
   =\prod_e e^{m_e-\lambda_e}(\lambda_e/m_e)^{m_e}
                                 +O(o(1)e^{C' D_\lambda}).
\end{equation}
The product has modulus at most $e^{D_\lambda/2}$ and differs
from one by at most $C'D_\lambda e^{C'D_\lambda}$.
\end{enumerate}
\end{lemma}

\begin{proof}
In one variable write $a=m_e\ge1$, $s=s_e$ and $\lambda=\lambda_e$.
For a complex number $w$, the normalized coefficient at $a-s$ is
\[
 F(w)=\frac{[z^{a-s}]\exp((\lambda+w)(z-1))}{e^{-a}a^a/a!}
   = e^{a-\lambda-w}\frac{(a)_s}{a^s}
                    \left(\frac{\lambda+w}{a}\right)^{a-s},
\]
where $(a)_s$ is a falling factorial and a zeroth power is one.
For real $\lambda\ge0$ we claim
\begin{equation}\label{complexw}
              |F(w)|\le\exp(2s+8|w|^2/a).
\end{equation}
Put $\zeta=x+\mathrm i y=(\lambda+w)/a$ and $\eta=|w|/a$. Then
$x\ge-\eta$, $|y|\le\eta$ and $(a)_s/a^s\le1$. For $x\ge1/4$,
$\log|\zeta|\le\log x+y^2/(2x^2)\le x-1+8y^2$. Thus
\[
 \log|F(w)|\le a(1-x)+(a-s)(x-1+8y^2)
      =s(1-x)+8(a-s)y^2\le\tfrac34 s+8a\eta^2 .
\]
For $0\le x<1/4$ we have $|\zeta|^2\le1/16+\eta^2$.
For $x<0$ the stronger $|\zeta|\le\eta$ follows from
$\Re w<-\lambda\le0$. In both cases, applying
$\log t\le t-1$ at $t=e^2|\zeta|^2$ and $e^2<8$ gives
\[
 \log|\zeta|\le (e^2|\zeta|^2-3)/2\le-5/4+4\eta^2,\qquad
 1-x\le1+\eta\le5/4+\eta^2 .
\]
Hence $a(1-x)+(a-s)\log|\zeta|\le 5s/4+5a\eta^2$.
This proves \eqref{complexw}, including $\zeta=0$ by continuity.
For complex $\lambda$ and $s=0$, use
$\log|1+v|\le\Re v+|v|^2/2$ with $v=(\lambda+w-a)/a$
to obtain $|F(w)|\le\exp((|\lambda-a|^2+|w|^2)/a)$.

The $k$th derivative at zero inserts $(z-1)^k$. Cauchy's bound
on radius $\sqrt{ka}$ therefore costs at most
$(C\sqrt{k/a})^k$ times the preceding exponential prefactor
at $w=0$. We may instead use $C^k$. For the real case expand the
binomial and apply \eqref{complexw} at zero with $s+j$ in place of
$s$ for $0\le j\le k$, omitting negative target counts.
For complex $\lambda$ write $v=(\lambda-a)/a$ and use
\[
 -a\Re v+(a-j)\log|1+v|
       \le -j\Re v+a|v|^2/2\le j/2+a|v|^2
             \qquad(0\le j\le a).
\]
Thus after the common prefactor $e^{2\sum s_e}$ or $e^{D_\lambda}$
is removed, a monomial $\prod_e(z_e-1)^{k_e}$ of total degree $k>0$
costs at most either $C^k$ or
$\prod_{k_e>0}(C\sqrt{k/m_e})^{k_e}$.

It remains to sum these bounds. In absolute coefficients,
\[
 f(1+u)=e^{\sum_e\lambda_e u_e}\, H(u),\qquad
 H(u)\ \preceq_{\rm abs}\
 \exp\left(M\sum_{j\ge2}(C_1 v)^j\right),
 \qquad v=\sum_e p_e u_e .
\]
Here the symbol means that every absolute coefficient is bounded
by the corresponding nonnegative coefficient on the right.
To see it, expand each logarithm at $u=0$ and remove the linear
terms. The absolute coefficients of $f_s(1+u)-1$ are bounded by
$\sum_{j\ge1}(Cv)^j$, and the series for the logarithm increases
the constant only exponentially in the degree. Exponentiate the
sum. The expansion converges absolutely for $|u_e|\le 2$ for
large $n$, since $\sum p_e=\alpha$.

For $2\le k\le M$ the degree-$k$ coefficient in the one-variable
majorant is at most $(C_2\sqrt{M/k})^k$, by evaluation at
$v=c\sqrt{k/M}$ for small $c>0$. For $k>M$ use $v=c$, obtaining
$C_2^k$. After the derivative estimates, the two sums beyond
the constant term are bounded respectively by
\[
 \sum_{2\le k\le M}
       \left(C_3\sum_e\sqrt{m_e/M}\right)^k
          +\sum_{k>M}(C_3\alpha)^k=o(1),
\]
because $\sum_e\sqrt{m_e/M}\le\sqrt{n^2\alpha}=o(1)$.
This proves the two estimates. The product assertion follows
from the log inequality above and, for $D_\lambda<1/4$, the
expansion of $\log(1+v)-v$ on $|v|\le1/2$.
\end{proof}

\subsection{A local probability estimate with forbidden positions}

\begin{proposition}\label{atoms}
Let $p_0$ be the probability that $M$ independent copies of $\Prb_A$
sum to $m$. Then
\begin{equation}\label{pcentral}
                p_0=(1+o(1))p_*,\qquad
                -\log p_0\le Cn^2\log M .
\end{equation}
Prescribe a nonnegative table on $L_0\le2M n^{-41/20}$ sheets
externally, with row and column sums $L_0$. Denote its total rare
usage by $S$. On the other sheets independently sample $\Prb_A$,
conditioned on each sheet to avoid its own set $F_s$ as in
\eqref{forbid}. The probability of obtaining $m$ in total is at most
\begin{equation}\label{pupper}
                 p_* \exp\{2S+o(1)(1+W_0)\}.
\end{equation}
\end{proposition}

\begin{proof}
For the upper bound assume the external table is entrywise at
most $m$, as otherwise the probability is zero. The generating
polynomial of the rare indicators on each remaining sheet satisfies
Lemma~\ref{poisson} by Lemma~\ref{tilt}, since the event of avoiding
$F_s$ has probability at least $1-f_s$. Thus the requested rare counts
cost at most $(1+o(1))\Pi e^{2S}$. Fix exactly which rare entries are
used on each sheet, and expose the whole matching on every sheet
that uses any. At most $R$ additional sheets are exposed. Those
left have independent laws $\Prb_H$ with the indicated prohibitions.
Lemma~\ref{localupper} proves \eqref{pupper} at any required chord sum.

For the central estimate we must match the means more accurately.
Let $m_c$ be the chord counts and $F$ a matching from $\Prb_A$.
Use Fourier inversion on the chords, with coefficient extraction
on the rare positions. The tree counts then follow from the margins.
Thus $p_0$ is the integral of
\begin{equation}\label{joint}
 e^{-\mathrm i t\cdot m_c}
 [z^{m_{\mathcal R}}]\left(\E_A e^{\mathrm i t\cdot X}
                          \prod_{e\in F\cap\mathcal R} z_e\right)^M .
\end{equation}
Off $\Omega$ first expose the sheets with rare uses as above.
By \eqref{rareupper} at zero external counts, their assignments
meeting the rare targets have probability at most $(1+o(1))\Pi$.
The remaining characteristic functions give \eqref{outerint},
so this integral is $o(G\Pi)$.

On $\Omega$ divide the one-sheet polynomial by $\chi(t)$.
Its coefficients at $1+u$ satisfy Lemma~\ref{poisson} by
$|\chi|\ge1/2$ and Lemma~\ref{tilt}. Its summed linear terms are
exactly \eqref{raremean}. By \eqref{rareexact}, after dividing
\eqref{joint} by $\Pi$, the integrand equals
\[
 \begin{gathered}
 \exp\{-MV(t)/2-\mathrm i M\kappa_3(t)/6+
               O(M\kappa_4(t)+MB_R(t))\}\,(1+\varepsilon(t)),\\
 |\varepsilon(t)|\le C(o(1)+MB_R(t))e^{CM B_R(t)} .
 \end{gathered}
\]
Here \eqref{rarephase} was used with $M\E_A X=m_c$.
Under the change to $g$ in Section~\ref{sec:gauss}, the Gaussian
part has mass $(1+o(1))G$. The cubic phase differs from one in
mean square by $o(1)$ by \eqref{cubic}. For every fixed $C$,
Cauchy--Schwarz, \eqref{fourth} and \eqref{smallexp} give
\[
 \E_g\one_\Omega(t)
 \big[\exp\{CM(\kappa_4(t)+B_R(t))\}-1\big]=o(1).
\]
This controls the remaining errors in absolute integral, using
$z e^z\le e^{2z}-1$ for $z\ge0$. We obtain \eqref{pcentral},
where the logarithmic estimate also uses Stirling's formula on
each of at most $n^2$ Poisson factors. All arguments include an
empty rare set, with $\Pi=1$.
\end{proof}

\section{Comparison at one coefficient}\label{sec:extract}

Use the matrix $A$ from Lemma~\ref{tilt}. The weight of every
matching projecting to $m$ is $A^m=\prod_{m_e>0} A_e^{m_e}$.
Thus if we divide all matching weights by $P_0^M$, the mass at
$m$ is $p_0$ in the trivial lift and $p_0 N_\pi(m)/N_0(m)$ in
the given lift. We will compare these two masses. By concavity
of $\log(1+d)$, the entrywise comparison in Lemma~\ref{tilt}
applied in each labelling gives
\begin{equation}\label{compareJ}
 (1-n^{-1/2})\J_y(\pi)\le\J_A(\pi)\le(1+n^{-1/2})\J_y(\pi).
\end{equation}

\subsection{Small losses}

Suppose $\J_A(\pi)\le\eps$ for a sufficiently small absolute
$\eps>0$. In a minimizing labelling put $D_0=\sum_a d_a$. Then
\[
            \J_A(\pi)\le D_0\le e^{\J_A(\pi)}-1 .
\]
Mark the moving edges of the lift. In the trivial lift mark the
corresponding edges with the same starting row copy and base
column. Let $Z$ count marks used in the trivial lift conditioned
on $m$. Exchangeability of the sheets gives
\begin{equation}\label{firstmoment}
  \E Z=\sum_{ija:\,\pi_{ij}(a)\ne a}y_{ij}
                         =(1+O(n^{-1/2}))D_0.
\end{equation}
The matchings using no marks coincide. A perfect matching of the
given lift cannot use exactly one mark, since departures equal
arrivals at each sheet.

For $t\ge1$, specify the exact set of $t$ moving edges used in the
given lift, or require $t$ particular marked edges in the trivial
lift (allowing further marks there). The normalized mass at $m$
in either case is at most
\begin{equation}\label{specify}
        C^t\prod_{\text{specified }e} A_e
            \begin{cases}
             p_0 & t\le M n^{-41/20},\\
             1 & t>M n^{-41/20}.
            \end{cases}
\end{equation}
Each lifted edge uses its base weight. To prove the estimate,
observe that on each touched sheet the numbers of removed rows and
columns must coincide, say $s$ each. Otherwise the completion
weight is zero. The sum of the $s$ is $t$, so at most $t$ sheets
are touched. Enlarge the within-sheet choices to all ordinary
edges. Complete the touched sheets first. Their projected table,
including the specified edges, has margins equal to the number of
touched sheets.

For the first range of \eqref{specify} apply \eqref{pupper} on
the untouched sheets with no prohibitions. Its factor $e^{2S}$
costs at most $e^{2t}$ on specified edges. In each touched sheet
boost the remaining rare weights by $e^2$. The resulting minor
has permanent at most
\[
 P_0 e^{Cs}\sum_{j\ge0}
         \frac{(2e^C(e^2-1)\alpha)^j}{j!}
\]
by expanding the increments on $j$ further positions and using
the deletion estimate in the proof of Lemma~\ref{tilt}.
Multiplication and \eqref{pcentral} give the first bound.
For the second drop the table requirement and use the same minor
bound without the boost.

The bound with $t=2$ in the trivial lift implies
$\E\binom{Z}{2}=O(D_0^2)$. In the given lift, summing the products
in \eqref{specify} at fixed $t$ costs at most $(C D_0)^t/t!$ before
the factor $p_0$. With the appropriate factor from \eqref{specify}, the sum for
$t\ge2$ is $O(p_0 D_0^2)$. To see the uniformity as $D_0$ tends
to zero, put $T=M n^{-41/20}$. The terms up to $T$ carry the
factor $p_0$. For the remaining terms, take $\eps\le\log 2$ so that
$D_0\le e^\eps-1\le1$. Then
\[
 \sum_{t>T}\frac{(CD_0)^t}{t!}
 \le D_0^2 \sum_{t>T}\frac{C^t}{t!}
 \le D_0^2 e^{-cT\log T}=o(p_0D_0^2).
\]
Indeed $M\ge n^{17/4}$ gives $T\ge n^{2.20}$ and
$\log T=\log M-(41/20)\log n\ge (44/85)\log M$.
Thus $T\log T/(n^2\log M)\to\infty$ uniformly, as needed for
\eqref{pcentral}.
Since $0\le\Prb(Z=0)-1+\E Z\le\E\binom{Z}{2}$,
\eqref{firstmoment} now gives
\begin{equation}\label{smallloss}
 \frac{N_\pi(m)}{N_0(m)}=1-(1+O(n^{-1/2}))D_0+O(D_0^2)
                                      \le e^{-D_0/2}.
\end{equation}
As $n\to\infty$ with $0<\J_y(\pi)\to0$, we have
$D_0\sim\J_A(\pi)\sim\J_y(\pi)$ by \eqref{compareJ} and the bounds
on $D_0$. Taking the negative logarithm in \eqref{smallloss} gives
$-\log(N_\pi(m)/N_0(m))\sim\J_y(\pi)$ in this joint limit.

\subsection{Retaining the loss under conditioning}

\begin{proof}[Completion of the proof of Theorem~\ref{coeff}]
It remains to consider $\J_A(\pi)>\eps$. Use
Proposition~\ref{marked} with marked set $\mathcal R$ of total
$A$-weight at most $2\alpha$. Write $Z_*=\mu x+J_*$. By
\eqref{renaming} we have $Z_*\ge\J_A(\pi)/4>\eps/4$.
If $Z_*\ge C_0 n^2\log M$ for a sufficiently large absolute
$C_0$, drop the table restriction. Then \eqref{budget} divided
in exponential form by $p_0$ gives
$N_\pi(m)/N_0(m)\le\exp(-7\cdot10^{-7}Z_*)$ by \eqref{pcentral}.

Otherwise first expose the used edges between pieces and all used
edges meeting the rectangle. This determines the external endpoint
counts $k_a$ and hence the set $\mathcal P$ of good pieces with $k_a=0$.
Expose also the internal matchings on all pieces outside $\mathcal P$.
Write $\omega=\omega(F)$ for these data. They determine $\mathcal P=\mathcal P(\omega)$, $K=K(\omega)$
and $S=S(\omega)$ without inspecting any edge internal to a retained piece.

Let $g(\omega)$ be the product of the exposed weights. Each $a\in \mathcal P(\omega)$
is a full sheet. Write $F_a$ for its set of inconsistent positions,
and $P_a$ for the permanent of $A$ with these positions set to zero.
Every tuple of allowed internal permutations on the retained sheets
completes $\omega$ uniquely. Thus the mass of all completions is
\begin{equation}\label{exposedmass}
 L(\omega):=\frac{1}{P_0^M}\sum_{F:\,\omega(F)=\omega}w(F)
      =\frac{g(\omega)}{P_0^M}\prod_{a\in \mathcal P(\omega)}P_a .
\end{equation}
Ignore data of zero mass. Dividing the weight of a completion by
the total weight of this class gives a product law $\Prb_\omega$.
On piece $a$ its factor is $\Prb_A$ conditioned to avoid $F_a$,
with normalizing permanent $P_a$. Let $\Prb_\omega(m)$ denote the
probability that the completion together with the exposed edges
projects to $m$. Summing the mass at $m$ by classes gives
\begin{equation}\label{totalmass}
 \frac{N_\pi(m)}{N_0(m)}
       =\frac1{p_0}\sum_\omega L(\omega)\Prb_\omega(m).
\end{equation}
Indeed, every matching projecting to $m$ occurs in exactly one
class and contributes $A^m/P_0^M$ to the sum. In the trivial lift
the same mass per matching gives $p_0=N_0(m)A^m/P_0^M$.

By \eqref{counts} and $h_a'=0$, the $A$-mass of $F_a$ is $D_a/2$.
Lemma~\ref{tilt} therefore gives
\[
 f_a=\sum_{e\in F_a}y_e\le(1+O(n^{-1/2}))D_a/2,\qquad
 W_0=\sum_{a\in \mathcal P(\omega)}f_a=O(Q)=O(J_*).
\]
Here $D_a\le\min(\tau,2Q_a)$ on good pieces. Since $J_*\le Z_*$,
\eqref{forbid} holds with a fixed constant independent of $\omega$.

Put $T=M n^{-41/20}$. If $K(\omega)\le T$, the number of sheets lost
is $L_0=M-|\mathcal P(\omega)|$. At most $2r^{150}Q$ pieces are not good, and
each good piece outside $\mathcal P(\omega)$ contributes at least one to $K(\omega)$.
Hence
\[
 0\le L_0\le \mu+2r^{150}Q+K(\omega)\le 2T .
\]
Indeed $M-k\le\mu$ and $r^{150}n^2\log M=o(T)$ uniformly for
$M\ge n^{17/4}$. Removing each retained sheet subtracts one from
every margin, so the exposed table has margins $L_0$ and rare
usage $S(\omega)$. By \eqref{pupper},
$\Prb_\omega(m)\le p_*\exp(2S(\omega)+o(Z_*))$.
The error is uniform in $\omega$ since $W_0=O(J_*)$ and $Z_*>\eps/4$.

By \eqref{exposedmass}, the part of \eqref{totalmass} with
$K(\omega)\le T$ satisfies
\[
\begin{aligned}
 \frac{1}{p_0}\sum_{\omega:\,K(\omega)\le T}L(\omega)\Prb_\omega(m)
 &\le \frac{p_*}{p_0}e^{o(Z_*)}\sum_{\omega:\,K(\omega)\le T}L(\omega)e^{2S(\omega)}\\
 &\le \frac{p_*}{p_0}e^{o(Z_*)}
          \sum_F\frac{w(F)}{P_0^M}e^{2S(F)+K(F)/n^{1/10}}.
\end{aligned}
\]
In the last step we summed over all completions and added a
nonnegative bonus in the exponent. By \eqref{budget} and
$p_*/p_0=1+o(1)$ this is at most $\exp(-8\cdot10^{-7} Z_*+o(Z_*))$.

If $K>T$ discard the table constraint, keeping the penalty from
$K/n^{1/10}$ in \eqref{budget}. This part of the ratio is at most
\[
 \exp\{-8\cdot10^{-7}Z_*+C n^2\log M-M n^{-43/20}\}.
\]
The last term dominates $n^2\log M$ since $17/4-43/20=2+1/10$.
The second bound divided by $\exp(-8\cdot10^{-7}Z_*)$ is thus
$o(1)$ uniformly in $M$. Since $Z_*>\eps/4$, the sum of the two
bounds is at most $\exp(-6\cdot10^{-7}Z_*)$ for large $n$.
Finally $Z_*\ge\J_A(\pi)/4\ge(1-n^{-1/2})\J_y(\pi)/4$.
Together with \eqref{smallloss} and \eqref{compareJ} this proves
\eqref{ctarget}. A lift trivial on the positive counts gives equality
by restriction to those positions. All others have $\J_y(\pi)>0$.
\end{proof}

\section{Why the deficit is logarithmic}\label{sec:example}

We give an exact comparison in which a large block moves between
sheets. This also puts an upper limit on the coefficient in
\eqref{target}.

\begin{proposition}\label{block}
In a nonnegative matrix of positive permanent, let a set $\mathcal C$ of
columns be proportional. Use a single permutation $\sigma$ on
$S\times \mathcal C$ for a row set $S$, and the identity elsewhere.
Let $p_j$ be the probability that a permutation chosen proportionally
to its weight in the original matrix sends exactly $j$ rows of
$S$ into $\mathcal C$. Then, at every order and sheet count,
\begin{equation}\label{blockformula}
 \frac{\per W}{(\per A)^M}=
       \prod_{C\text{ cycle of }\sigma}\ \sum_j p_j^{|C|}.
\end{equation}
For the uniform matrix $A_{ij}=1/n$, writing $s=|S|$, $v=|\mathcal C|$
with $s,v\le n/2$, and $m_\sigma$ for the number of moved sheets,
\[
 p_j=\frac{\binom{s}{j}\binom{n-s}{v-j}}{\binom{n}{v}},
 \qquad \J(W)=m_\sigma\log(1+sv/n).
\]
\end{proposition}

\begin{proof}
Scale the columns in $\mathcal C$ to be identical. In each sheet prescribe
the assignments outside $\mathcal C$. This leaves $v$ rows, of which $j_a$
belong to $S$ on sheet $a$. At sheet $a$ the number arriving is
$v-j_a+j_{\sigma^{-1}(a)}$. Thus the remaining assignment is possible
exactly when the counts are constant around each cycle, provided
all remaining rows have positive weight into $\mathcal C$. In this case each
target sheet has $v!$ assignments. The total weight of these
assignments over all sheets equals the product of the original
completion weights by column identity. Zero completion weights
give zero on both sides. This proves \eqref{blockformula} and
uniform sampling gives the displayed probabilities.

For the uniform matrix, choose one representative vertex uniformly
from each of the two row groups and the two column groups, independently.
Replace the relabellings within each group by the relabelling at its
representative. For each sheet the expected new $d_a$ equals the
old $d_a$. Concavity of $\log(1+d_a)$ shows that some optimum is
constant within each group. Around the resulting four blocks the
product of the four permutations, with inverses on backward edges,
is conjugate to $\sigma$ or its inverse. Every sheet it moves is
moved by at least one block permutation. Each block has mass at
least $sv/n$, giving the claimed minimum since the original
labelling attains it. Empty groups give the formula directly.
\end{proof}

Column proportionality matters for the identity. Take $n=4$ with
indices modulo four and entries two for $j-i=0,1$ and one otherwise.
For $S=\mathcal C=\{0,2\}$ the base weights at counts $0,1,2$ are $25,80,25$.
With a transposition the lifted permanent is $7812$, exceeding the
sum $7650$ of the three squares, yet below $130^2$. These numbers
can be obtained by assigning the first row successively to each
available column and recursing on the remaining rows.

Take $n$ divisible by four, $s=v=n/2$ and $M=2$ with a transposition.
Then $\max_j p_j=p_{n/4}=\Theta(n^{-1/2})$ by Stirling's formula.
Also $\sum_j p_j^2=\Omega(n^{-1/2})$ by Cauchy--Schwarz, since
the variance of the hypergeometric count is at most $n$ and an
interval of $O(\sqrt n)$ terms has probability at least $3/4$.
Hence
\[
  -\log\frac{\per W}{(\per A)^2}
       =\tfrac12\log n+O(1)=\tfrac14\J(W)+O(1).
\]
Disjoint transpositions repeat this example at every even $M$.
Thus a universal coefficient in \eqref{target} cannot exceed $1/4$.
The same representative argument in the proof of
Proposition~\ref{block} applies to the linear objective $\sum_a d_a$,
since taking representatives preserves its expectation. Its minimum
is $m_\sigma sv/n$, equal to $n/2$ for the single transposition here.
Thus even on the uniform base no positive constant times the minimum
total moved weight can replace the logarithmic penalty.
At the opposite scale, a single swapped entry on two sheets costs
$-\log(1-2/n+2/n^2)\sim2/n$ as $n\to\infty$.

\subsection{Sharpness for individual coefficients}

Suppose Theorem~\ref{coeff} applies with no rare positions and
only a fixed number $j$ of sheets involved in the permutations,
all others fixed pointwise. Then with $A$ from Lemma~\ref{tilt},
\begin{equation}\label{few}
 \frac{N_\pi(m)}{N_0(m)}
       =(1+o(1))\frac{\per(A^\pi)}{(\per A)^M}.
\end{equation}
In fact expose these $j$ sheets under the matching law of the
lift. Every possible projected table on them is a sum of $j$
permutation matrices on $\mathcal H$, by Hall's theorem. The probability
of the required remainder on the other $M-j$ sheets is uniformly
$(1+o(1))G$. To see this, in the central Fourier integral the change
of target relative to the mean contributes a phase of size at most
$j w(t)=o(1)$ on $\Omega$ by \eqref{centerwidth}. Also
$jV(t)\le j w(t)^2=o(1)$. Thus the same estimates as for
\eqref{pcentral} apply, including \eqref{outerint}. Average over
the exposed sheets and use \eqref{ratio}.

Now take $4\mid n$, $n\mid M$, $M\ge n^{17/4}$, with all counts $M/n$.
Use $A_{ij}=1/n$ and the block of size $n/2$ by $n/2$ above,
interchanging two sheets and fixing the rest. Proposition~\ref{block}
and \eqref{few} give
\[
 -\log\frac{N_\pi(m)}{N_0(m)}
       =\tfrac12\log n+O(1)=\tfrac14\J_y(\pi)+O(1).
\]
Thus the logarithmic order is necessary also for coefficients.

\newpage
\noindent
There is an exact identity at the other extreme for every $n,M$.
Use any permutation $\sigma$ at just one position $e$ and fix all
other entries. For every table with the required margins,
\begin{equation}\label{oneswitch}
 \frac{N_\pi(m)}{N_0(m)}=
 \frac{[z^{m_e}]\prod_{C\text{ cycle of }\sigma}(1+z^{|C|})}
      {\binom{M}{m_e}} .
\end{equation}
In a matching of the lift let $S_e$ consist of the starting sheets
using $e$. The target sheets using $e$ are $\sigma(S_e)$, and all
other edges stay on their sheets. Balance forces $\sigma(S_e)=S_e$.
Undoing the switch therefore gives exactly the lists counted by
$N_0(m)$ in which the sheets using $e$ form a union of cycles.
That set is uniform among subsets of size $m_e$ by exchangeability.
This proves \eqref{oneswitch}. For a transposition the ratio becomes
\[
                     1-\frac{2m_e(M-m_e)}{M(M-1)} .
\]
In particular, if $m_e=1$ the loss in the ratio is just $2/M$.

\subsection{Why the normalized probabilities need not be ordered}

Take $n=M=3$, all weights and all target counts one. Transpose
sheets two and three at entries $(2,3),(3,2)$ only. The trivial
lift has $6^3=216$ matchings and $6\cdot2=12$ at the target.
The first sheet of the given lift is independent. In the other
two sheets the numbers of crossings in the two directions agree.
Zero in each direction gives $3^2$ choices and two gives one.
One in each direction at the same position gives two choices,
and at different positions gives $2(2!)^2$. Hence the total is
$6(9+1+2+8)=120$.

After choosing the first sheet the target requires one use of
each edge of a six-cycle. In two of the six choices precisely
one switched position remains, which is impossible. For each
of the other four choices, choosing one of two sheet labels on
the first edge forces all others. The two incidences at each
vertex require opposite labels, and the number of switches around
the cycle is even, so both choices work. Thus
\[
          \frac{8}{120}>\frac{12}{216},
          \qquad N_\pi(m)=8<12=N_0(m).
\]
We can also see the completion factor in \eqref{exposedmass} in this
example. Scale the base to $A_{ij}=1/3$, which preserves both ratios.
Expose the last two sheets and leave only the first unexposed.
Here $P_0=2/9$ and each of the twenty data sets has
$g(\omega)/P_0^3=3^{-6}/(2/9)^3=1/8$. Exactly eight admit a completion
to the target, each by a unique permutation on the first sheet.
For each of these, the completion permanent is $2/9$ and the
conditional probability of the required permutation is $1/6$.
Thus \eqref{totalmass} gives
\[
 \frac1{p_0}\sum_\omega L(\omega)\Prb_\omega(m)
 =\frac{8}{12/216}\cdot\frac18\cdot\frac29\cdot\frac16
 =\frac23 .
\]

\clearpage
\subsection*{Scope}
We have not optimized the powers or the deficit constant, or obtained
a numerical value of the threshold $n_0$. The coefficient theorem
does not cover the all-ones table with $M=n$. More generally,
a result for every table at all sufficiently large orders and all
sheet numbers would imply the unrestricted coefficient inequality
by adjoining a diagonal block $M I$. The corresponding scalar
padding uses an identity matrix. The mixing and density assumptions
exclude these extensions. Both individual comparisons in full
generality remain open in this work.

\end{document}